%% file: main.tex
\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage[a4paper,margin=2.6cm]{geometry}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title[Gradient flow of linear networks]{Linear networks of every depth: gradient flow reaches a global minimum exponentially fast from almost every start}
\author{Sebastian Senge}
\address{Independent Researcher}

\begin{document}

\begin{abstract}
A linear network of depth $N$ computes the product $W_N\cdots W_1$ of $N$ matrices of arbitrary sizes. We train it by gradient flow on the squared loss $\tfrac12|W_N\cdots W_1X-Y|^2$ for arbitrary data $X$ and $Y$. For every depth, every choice of widths and all data, almost every starting point gives a solution that converges to a global minimizer, and it does so exponentially fast, with a rate that depends on the start. The limit is a Morse-Bott minimizer. For one and two layers no assumption is needed. For three or more layers the proof uses the non-oscillation theorem of arXiv:2612.33902, Theorem 1.1, a preprint by other authors that comes with a Lean formalization. Convergence to a global minimizer from almost every start was also proved in independent concurrent work. We also give a rank test that decides whether a global minimizer is Morse-Bott, an example with polynomial decay of the loss from a start of measure zero, and, for square layers, identity input and an invertible target, the decay rates of the loss and of the distance along every solution that converges to a bad critical point with positive semidefinite Hessian: the excess loss is $O(t^{-k/(k-2)})$ and the distance is $O(t^{-1/(k-2)})$, where $k\ge3$ is the number of singular layers at the limit. All proofs are written out in the appendices.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background}

A \emph{linear network} with $N$ layers and widths $p_0,\ldots,p_N$ is given by matrices $W_i\in\mathbb R^{p_i\times p_{i-1}}$, $1\le i\le N$, and realizes the linear map $x\mapsto W_N\cdots W_1x$. Given inputs $X\in\mathbb R^{p_0\times\mathsf m}$ and targets $Y\in\mathbb R^{p_N\times\mathsf m}$, the weights are trained on the squared loss
\[
 L(W)=\tfrac12\,|W_N\cdots W_1X-Y|^2
\]
with the Frobenius norm, by gradient flow $\dot W=-\nabla L(W)$. The function class is linear, so the only source of difficulty is the parametrization by a product. For one layer the loss is a convex quadratic. From two layers on it is in general not convex, and the weight space can contain critical points that are not global minimizers. We call such points \emph{bad}.

A standard route to global convergence for a loss with few bad critical points is the strict-saddle argument: if every bad critical point has a negative Hessian eigenvalue, the set of starts whose solution converges to a bad point has measure zero (Lemma~\ref{lem:strict}). For two layers every bad critical point is a strict saddle (Lemma~\ref{lem:psd} and the remark after it), so this argument is complete. For three or more layers it stops. If $N\ge3$ and the reduced target $M$ of Section~\ref{sec:setting} is nonzero, the all-zero weights are a bad critical point at which the Hessian is zero, so no negative eigenvalue is available. Figure~\ref{fig:flat} shows the simplest example. For square layers, $X=I$ and an invertible target, the whole Hessian vanishes at every critical point with zero product and positive semidefinite Hessian.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\draw[->] (-1.8,0)--(3.0,0) node[right]{$s$};
\draw[->] (0,-1.5)--(0,2.4) node[above]{$\ell(s)$};
\draw[thick,domain=-0.95:1.4,samples=80] plot ({\x*1.7},{-\x*\x*\x+0.5*\x*\x*\x*\x*\x*\x});
\fill (0,0) circle (1.5pt);
\end{tikzpicture}
\caption{Three scalar layers with $X=Y=1$, restricted to the diagonal $W_1=W_2=W_3=s$. The function $\ell(s)=L(s,s,s)-L(0,0,0)=-s^3+\tfrac12s^6$ has vanishing first and second derivative at $s=0$, and the origin is not a minimizer. The Hessian of $L$ at the origin is zero, so the origin is a bad critical point without a negative Hessian eigenvalue.}\label{fig:flat}
\end{figure}

In~\cite{BRTW} it was shown that for $N\ge3$ and $X$ of full row rank the limiting product minimizes the loss among matrices of its own rank, and it was conjectured that almost every start converges to a global minimizer. A conjecture of the same kind for networks trained in transformed weights is stated in~\cite{CLC}.

\subsection{Previous best results}

Table~\ref{tab:prev} lists the closest earlier statements.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{p{2.9cm}p{5.3cm}p{4.3cm}}
\hline
Statement & Previous best result & This paper\\
\hline
Two layers, convergence to a global minimizer from almost every start & For $X$ of full row rank~\cite{BRTW} & All $X$ and $Y$ (Theorem~\ref{thm:main})\\
Three or more layers, convergence to a global minimizer from almost every start & The limiting product minimizes the loss among matrices of its own rank, for $X$ of full row rank~\cite[Theorem 39(a)]{BRTW}. Convergence to a global minimizer is conjectured~\cite[Conjecture 41(a)]{BRTW}. Conjecture 1 of~\cite{CLC} is proved there for one hidden layer under an additional assumption. Without Theorem~\ref{thm:NO}: three layers and arbitrary data~\cite{LAIF3}, and four layers with $X=I$ outside one regime of the widths and the rank of $Y$~\cite{LAIF4} & Convergence for every depth, all widths and all data, assuming Theorem~\ref{thm:NO} (Theorem~\ref{thm:global}); both conjectures follow (Corollary~\ref{cor:conj})\\
Two layers, exponential rate & Exponential rate from every start for which the covariance of the stacked incoming and outgoing weights of the hidden neurons has a positive support gap~\cite{ZP}. A positive definite covariance suffices, so this covers almost every start when the hidden width is at least $p_0+p_2$ (with $p_0$ and $p_2$ the input and output dimension). Linear rate for gradient descent with small steps on matrix factorization, from almost every start of the form $(MA,B)$, with $M$ the matrix to factorize and $(A,B)$ in a bounded open set~\cite[Theorem 4.15]{JO} & Exponential rate from almost every start, all widths, all $X$ and $Y$\\
Three or more layers, exponential rate & Some cases for three layers with $XX^T=I$~\cite{LAIF3}. Depth at least three with a layer of width one, $XX^T=I$, distinct singular values of $YX^T$ and a set of balanced starts~\cite[Theorems 4.8 and 4.9]{CLZ} & Exponential rate from almost every start, every depth, all widths, all data, assuming Theorem~\ref{thm:NO}\\
Decay at bad critical points with positive semidefinite Hessian, square layers, $X=I$, invertible target & To our knowledge not stated in~\cite{BRTW,CLC} & Excess loss $O(t^{-k/(k-2)})$, distance $O(t^{-1/(k-2)})$ (Theorem~\ref{thm:local})\\
\hline
\end{tabular}
\caption{Comparison with earlier results. Independent concurrent work~\cite{OSM} also proves the convergence statements and, with the rates given there, the exponential rate from almost every start if $\operatorname{rank}(YX^T)\ge\min(\operatorname{rank}X,p_1,\ldots,p_N)$.}\label{tab:prev}
\end{table}

If all hidden widths are at least the input dimension $p_0$ and $\operatorname{rank}(Y\Pi_X)$ equals the output dimension, with $\Pi_X$ the orthogonal projection onto the row space of $X$, then every global minimizer has Kurdyka-\L ojasiewicz exponent $1/2$~\cite[Proposition 4.19]{JO}, and solutions converging to it converge exponentially. In this case the exponential rate from almost every start follows from the convergence results in the table, for two layers when $X$ has full row rank~\cite{BRTW}, and for more layers assuming Theorem~\ref{thm:NO}. The results below also cover narrow layers, targets of lower rank and, for two layers, $X$ without full row rank. If $\operatorname{rank}(YX^T)$ is at least the smallest of $\operatorname{rank}X,p_1,\ldots,p_N$, this also follows from the independent concurrent work~\cite{OSM} described below. Gradient descent for matrix sensing with two factors is studied in~\cite{XDD}, with exponential rates with high probability from small imbalanced random starts. Critical points without a negative Hessian eigenvalue are studied for general functions by a blow-up in~\cite{AHW}, which gives a null set of starts converging to saddles of finite order under two conditions: on the unit sphere all critical points of the leading homogeneous term of the loss difference must be isolated, and at each such point with non-negative value the Hessian on the sphere must have a negative direction.

Without Theorem~\ref{thm:NO}, convergence to a global minimizer from almost every start is known for three layers and arbitrary data~\cite{LAIF3}, and for four layers with $X=I$ outside one regime of the widths and the rank of $Y$~\cite{LAIF4}.

\medskip\noindent\textbf{Independent concurrent work.} Convergence to a global minimizer from almost every start, for every depth $N\ge2$, all widths and all data, was proved independently in~\cite{OSM}, also with the non-oscillation theorem of~\cite{DJK}. There the starts with a bad limit are shown to have packing dimension at most $D-1$, where $D$ is the dimension of the weight space, which implies measure zero, and this bound is shown to be attained for suitable data. The main theorem of~\cite{OSM} and the two conjectures it implies, Conjecture 41(a) of~\cite{BRTW} and the overfitting conjecture of~\cite{CLC}, are verified in Lean, together with the Lean proof of the non-oscillation theorem by the authors of~\cite{DJK}. The proof of Theorem~\ref{thm:global} given here was found independently. Both proofs compare solutions after rescaling by the sizes of groups of eigenvalues, and both use a normal form of the loss near a bad critical point and the vanishing of two products of layers with no layer in common.

The two papers also overlap in the speed of convergence. In~\cite[Section~10]{OSM} a gradient inequality with an explicit exponent is proved near every critical point. It follows there that every solution converging to a global minimizer does so exponentially if $\operatorname{rank}(YX^T)$ is at least the smallest of $\operatorname{rank}X,p_1,\ldots,p_N$; in the present paper this is the saturated case of Theorem~\ref{thm:rank}, in which every global minimizer is Morse-Bott. Together with the convergence theorem of~\cite{OSM} this gives an exponential rate from almost every start in that case. If $\operatorname{rank}(YX^T)$ is smaller, the bound of~\cite{OSM} for every such solution is $O(t^{-N/(N-1)})$ for the excess loss. Proposition~\ref{prop:poly} shows that this order is attained, and Theorem~\ref{thm:main} shows that almost every start nevertheless gives an exponential rate. At bad critical points the gradient inequality of~\cite{OSM} has the exponent $1-1/N$ in the setting of Theorem~\ref{thm:local}, which by integration yields the bounds of that theorem with $k=N$. The exponential rate from almost every start for smaller $\operatorname{rank}(YX^T)$, the rank test, and the dependence of the exponent and of the decay rates on the number $k\le N$ of singular layers are, to our knowledge, not treated in~\cite{OSM}.

\subsection{Results}

Let $N\ge1$, let $p_0,\ldots,p_N$ be positive integers, and let $W_i\in\mathbb R^{p_i\times p_{i-1}}$, $X\in\mathbb R^{p_0\times\mathsf m}$, $Y\in\mathbb R^{p_N\times\mathsf m}$ be arbitrary. Let $L$ be as above. The notation is fixed in Section~\ref{sec:setting}. The non-oscillation theorem on which the results for $N\ge3$ rest is stated in Section~\ref{sec:NO} (Theorem~\ref{thm:NO}). It is a theorem of the preprint arXiv:2612.33902, Theorem 1.1, by other authors, who also provide a Lean formalization of it~\cite{DJK}. We do not prove it. Every statement below that uses it says so.

\begin{theorem}[Main theorem]\label{thm:main}
Let $N\ge1$, let $p_0,\ldots,p_N$ be arbitrary widths and let $X,Y$ be arbitrary. If $N\ge3$, assume the non-oscillation theorem, Theorem~\ref{thm:NO} (arXiv:2612.33902, Theorem 1.1). If $N\le2$, no assumption is made. Then for almost every start the solution of $\dot W=-\nabla L(W)$ converges to a Morse-Bott global minimizer $W_\infty$ (defined in Section~\ref{sec:setting}), and there are constants $C,c>0$, depending on the start, such that
\[
 L(W(t))-\min L\le Ce^{-ct},\qquad |W(t)-W_\infty|\le Ce^{-ct}\qquad\text{for all }t\ge0 .
\]
\end{theorem}

The following statement is the convergence part of the main theorem, and it is the step at which the non-oscillation theorem enters.

\begin{theorem}[Convergence to a global minimizer]\label{thm:global}
For every $N\ge1$, all widths and arbitrary $X,Y$, almost every start converges to a global minimizer of $L$. For $N\ge3$ this assumes Theorem~\ref{thm:NO}.
\end{theorem}

The proof of Theorem~\ref{thm:global} needs a statement about polynomial gradient flows that we prove from Theorem~\ref{thm:NO}. For a real polynomial $\varphi$ on $\mathbb R^n$ and $V=\nabla\varphi$, write $\lambda(x)$ for the largest eigenvalue of the symmetric matrix $DV(x)$.

\begin{theorem}[Polynomial gradient flows]\label{thm:poly}
Assume Theorem~\ref{thm:NO}. Let $V$ be the gradient of a real polynomial on $\mathbb R^n$, $n\ge1$. The starts of bounded forward solutions of $x'=V(x)$ with
\[
 \lambda(x(t))\longrightarrow0,\qquad\liminf_{t\to\infty}t\lambda(x(t))>0
\]
form a Lebesgue null set.
\end{theorem}

Whether a global minimizer is Morse-Bott can be read off from ranks of partial products.

\begin{theorem}[Rank test]\label{thm:rank}
Let $d=\operatorname{rank}X$, $d_0=d$, $d_i=p_i$ for $i\ge1$, $\rho=\operatorname{rank}(YX^T)$, $\underline d=\min_{0\le i\le N}d_i$ and $R=\min(\underline d,\rho)$. Put $D_*=\sum_{i=1}^Nd_id_{i-1}$ and $D_{\rm in}=p_1(p_0-d)$. At a global minimizer put
\[
 l_i=\operatorname{rank}(W_i\cdots W_1X)\ (0\le i\le N),\qquad s_i=\operatorname{rank}(W_N\cdots W_{i+1})\ (1\le i\le N),\qquad s_0=R,
\]
with empty products equal to the identity, so $l_0=d$, $s_N=d_N$ and $l_N=R$, and
\[
 m_i=l_{i-1}-l_i,\qquad n_i=s_i-s_{i-1}\ (1\le i\le N),\qquad h_i=d_i-l_i-s_i+R\ (0\le i\le N).
\]
\begin{enumerate}
\item[(a)] If $d=0$, every tuple is a Morse-Bott minimizer with zero Hessian.
\item[(b)] If $d>0$ and $\underline d\le\rho$ (the saturated case), every global minimizer is Morse-Bott, and the Hessian rank in the active variables (the variables $W_1U,W_2,\ldots,W_N$ of Section~\ref{sec:active}) is $R(d+d_N-R)-e$, where $e$ counts the pairs $i\le R<j\le\rho$ of equal singular values of $Y\Pi_X$ in decreasing order, with multiplicities.
\item[(c)] If $d>0$ and $\rho<\underline d$, the Hessian kernel at a global minimizer in the active variables has dimension
\begin{equation}\label{eq:hess-kernel}
 D_*-R(d+d_N-R)-\sum_{1\le j\le i\le N}n_jm_i .
\end{equation}
The local dimension of the active minimum set equals~\eqref{eq:hess-kernel} precisely when the minimizer is Morse-Bott. Both conditions are equivalent to the absence of a pair
\begin{equation}\label{eq:pair}
 1\le i<j\le N,\qquad m_in_j>0,\qquad h_ih_{i+1}\cdots h_{j-1}>0 .
\end{equation}
In full weight space the Hessian rank is unchanged, and $D_{\rm in}$ is added to the kernel dimension and to the local dimension.
\end{enumerate}
Here the local dimension of a set is the largest dimension of smooth submanifolds contained in it in arbitrarily small neighbourhoods.
\end{theorem}

Decay can be polynomial from exceptional starts.

\begin{proposition}[Polynomial decay]\label{prop:poly}
For every $N\ge2$ and every $a>0$ there are data and a start with
\[
 L(W(t))-\min L=\tfrac12\big(a^{-(2N-2)}+(2N-2)t\big)^{-N/(N-1)} .
\]
\end{proposition}

So ``almost every start'' in Theorem~\ref{thm:main} cannot be replaced by ``every start that converges to a global minimizer''. For three layers one special case needs no assumption.

\begin{corollary}[Three layers with a width-one layer]\label{cor:three}
For three layers with $YX^T=0$ and a hidden layer of width one, the conclusion of Theorem~\ref{thm:main} holds without Theorem~\ref{thm:NO}.
\end{corollary}

The next result concerns bad critical points with positive semidefinite Hessian and needs no assumption. Take $N\ge3$, all widths equal to $n$, $X=I_n$ and an invertible target $M=Y$, so $L(W)=\tfrac12|W_N\cdots W_1-M|^2$. A critical point is \emph{non-strict} if its Hessian is positive semidefinite. A layer $W_i$ is \emph{singular} at a point if $\operatorname{rank}W_i<n$.

\begin{theorem}[Local decay rates]\label{thm:local}
Let $q$ be a non-strict bad critical point and let $k$ be its number of singular layers. Then $3\le k\le N$, and there are a neighbourhood of $q$ and $c>0$ such that on this neighbourhood
\[
 |\nabla L(W)|\ge c\,|L(W)-L(q)|^{1-1/k}.
\]
The exponent cannot in general be decreased for fixed $k$, even on the side $L>L(q)$. For every solution that converges to $q$ and $e(t)=L(W(t))-L(q)$, on a tail
\[
 e(t)=O(t^{-k/(k-2)}),\qquad |W(t)-q|\le\int_t^\infty|\dot W(s)|\,ds\le Ce(t)^{1/k}=O(t^{-1/(k-2)}).
\]
The same bounds hold with $k$ replaced by $N$. The tail and the constants in the time estimates may depend on the solution.
\end{theorem}

Theorem~\ref{thm:global} also settles the two conjectures mentioned above, under the same assumption.

\begin{corollary}[Two conjectures]\label{cor:conj}
Assume Theorem~\ref{thm:NO}. Both of the following assertions hold, with Lebesgue measure on the full weight space.
\begin{enumerate}
\item[(i)] Conjecture 41(a) of~\cite{BRTW}. If $XX^T$ is invertible, then for every $N>2$, all widths and every $Y$, almost every start of the Euclidean factor flow of $L$ converges to a global minimizer over all tuples.
\item[(ii)] Conjecture 1 of~\cite{CLC}. Let $N=\ell+1$ with $\ell\ge1$ hidden layers, $\mathsf m\ge d_x=p_0\ge d_y=p_N$ and all hidden widths at least $d_y$. Suppose $X,Y$ have full row rank and $YX^T(XX^T)^{-1}XY^T$ has distinct positive eigenvalues. Under these assumptions of~\cite{CLC} (Assumptions 1 to 3 there), almost every start of the Euclidean flow in the barred weights of~\cite[Definition 2.1]{CLC} converges to a global minimizer. The limiting product in the original weights is $YX^T(XX^T)^{-1}$.
\end{enumerate}
\end{corollary}

Part (ii) concerns the flow in transformed weights, which is the flow above with identity input.

All results are proved in the appendices. Theorem~\ref{thm:global} is proved in Appendices~\ref{app:A} to~\ref{app:E}, Theorem~\ref{thm:poly} in Appendix~\ref{app:C}, Corollary~\ref{cor:conj} at the end of Appendix~\ref{app:E}, Theorem~\ref{thm:local} in Appendix~\ref{app:F}, Theorem~\ref{thm:rank} in Appendix~\ref{app:G}, Theorem~\ref{thm:main} in Appendices~\ref{app:G}, \ref{app:H} and~\ref{app:I}, and Corollary~\ref{cor:three} and Proposition~\ref{prop:poly} in Appendix~\ref{app:J}.

\section{Setting and notation}\label{sec:setting}

Let $N\ge1$ and $p_0,\ldots,p_N,\mathsf m$ be positive integers. The weight space is $\mathcal W=\prod_{i=1}^N\mathbb R^{p_i\times p_{i-1}}$ with the sum of the Frobenius inner products $\langle A,B\rangle=\operatorname{tr}(A^TB)$. We write $|\cdot|$ for the resulting norm, also for vectors and single matrices, and $\|\cdot\|$ for the operator norm. The data are $X\in\mathbb R^{p_0\times\mathsf m}$ and $Y\in\mathbb R^{p_N\times\mathsf m}$, and
\[
 L(W)=\tfrac12|W_N\cdots W_1X-Y|^2,\qquad\dot W=-\nabla L(W).
\]
A \emph{start} is the tuple $W(0)$. A set is \emph{null} if it has Lebesgue measure zero, and \emph{almost every start} means all starts outside a null set. All times are forward times. We write $f\asymp g$ for two-sided comparison by positive constants. The minimum of $L$ is taken over all weights and can be positive, for example when a hidden layer is narrow. A critical point that is not a global minimizer is \emph{bad}. A critical point is a \emph{strict saddle} if its Hessian has a negative eigenvalue and \emph{non-strict} if its Hessian is positive semidefinite.

A global minimizer $q$ is \emph{Morse-Bott} if the critical points near $q$ form a smooth manifold whose tangent space at $q$ is the kernel of the Hessian of $L$ at $q$. Locally this manifold consists of minima, since $L$ is constant along its paths. The loss then grows quadratically in every direction transverse to the minimizers.

\begin{proposition}[Basic convergence]\label{prop:basic}
For arbitrary $X,Y$ every solution exists for all $t\ge0$, is bounded, has finite length and converges to a critical point.
\end{proposition}

This needs no assumption and is proved in Appendix~\ref{app:A}.

\medskip\noindent\textbf{Reduced data.} Put $d=\operatorname{rank}X$, $d_0=d$ and $d_i=p_i$ for $i\ge1$. If $d>0$ let $[U\ U']$ be orthogonal with the columns of $U$ spanning $\operatorname{im}X$, and
\[
 Z=U^TX,\quad S=ZZ^T,\quad Q_X=Z^TS^{-1/2},\quad M=YQ_X,\quad\rho=\operatorname{rank}M=\operatorname{rank}(YX^T).
\]
The loss depends on $W_1$ only through $V=W_1U$ and equals $c_X+\tfrac12|F-M|^2$, where $c_X=\tfrac12|Y(I-\Pi_X)|^2$, with $F=W_N\cdots W_2VS^{1/2}$ (Section~\ref{sec:active}). We write $R=\min(\rho,d_1,\ldots,d_{N-1})$. Then $R=\min(\underline d,\rho)$ with $\underline d=\min_{0\le i\le N}d_i$, because $\rho\le\min(d_0,d_N)$, and $\min L=c_X+\tfrac12\sum_{j>R}\sigma_j(M)^2$ with the singular values $\sigma_j$ in decreasing order.

\medskip\noindent\textbf{Residual data.} At a critical point let $r=\operatorname{rank}F$. In suitable orthonormal bases $F=\operatorname{diag}(\Lambda,0)$ and $M=\operatorname{diag}(\Lambda,T)$, where $\Lambda=\operatorname{diag}(s_1,\ldots,s_r)$ lists the retained positive singular values and $T=\operatorname{diag}(D,0)$ with $D=\operatorname{diag}(t_1,\ldots,t_m)$, $m=\rho-r$, the omitted positive singular values. Near the critical point the weights have local coordinates $(u,z,X_1,\ldots,X_N)$ in which $X_i$ is a residual layer of size $b_i\times b_{i-1}$, $b_i=d_i-r$, $\Psi=X_N\cdots X_1$ is the residual product, and
\[
 L-c_X=\tfrac12|u|^2+\tfrac12|\Psi+w(u)-T|^2,\qquad w(u)=u_{21}(\Lambda+u_{11})^{-1}u_{12}
\]
(Section~\ref{sec:productcoords}).

\medskip\noindent\textbf{Local notation.} Each appendix fixes its own auxiliary symbols at the place where they occur. Appendix~\ref{app:C} uses notation local to a polynomial field $V$ and independent of the network notation. A symbol keeps such a meaning only inside the subsection that defines it. The letters $A,P,J,H,K,L_i,R_i$ have the meaning of Section~\ref{sec:residual} wherever Lemma~\ref{lem:psd} is used. Symbols such as $A_0,B_0,C_0,J_0,D_0$ in Appendix~\ref{app:D} and $B_i$ in Appendix~\ref{app:E} are local. Appendices~\ref{app:F} to~\ref{app:I} use some of these letters for other objects, and say so where they do.

\section{Overview of the proof}\label{sec:overview}

\subsection{Reduction and basic convergence}

Only the part of the weights that is seen by the data matters, so we first reduce to an active problem with a target $M$ and a product $F$ that ranges over all matrices of rank at most $\min(d,d_1,\ldots,d_N)$ (Section~\ref{sec:active}). For $N=1$ the flow is linear and is solved explicitly. For $N\ge2$ the products of the layers have conserved matrices $W_{i+1}^TW_{i+1}-W_iW_i^T$, which bound the solutions. Finite length and convergence of every solution follow from a \L ojasiewicz-type estimate that we prove directly for polynomial losses by semialgebraic geometry (Proposition~\ref{prop:basic}, Section~\ref{sec:finitelength}).

\subsection{Why the strict-saddle argument stops, and how the proof continues}

For $N=2$ every bad critical point is a strict saddle. For $N\ge3$ a bad critical point $q$ with positive semidefinite Hessian has a local description by product coordinates (Section~\ref{sec:productcoords}). Near $q$ the loss is a constant plus half the squared distance from the product to $M$. After block elimination the retained singular values of $M$ are decoupled, and what remains is a residual network of the same depth whose product is zero at $q$ and whose target $T$ contains exactly the positive singular values of $M$ that the limit misses. At such a point the Hessian of the residual loss is the positive semidefinite form $|H\,dK\,P|^2$ of Lemma~\ref{lem:psd}, where $H$ and $P$ collect the blocks of the outer layers that belong to the null spaces of $T$ and $K$ is the product of the middle layers. It is zero when $T$ is invertible.

We show that the starts converging to such a point form a null set by a comparison of two solutions. Write $\lambda$ for the largest expansion rate, that is the largest eigenvalue of $-D^2L$ along the solution. Two nearby solutions that both converge to the same kind of point can be compared by their difference $d$. If $\lambda$ is not too small, in the sense $t\lambda\ge b>0$ eventually, then in a suitable cone the component of $d$ along the most expanding direction grows like a positive power of $t$, so distinct such solutions cannot remain close. This gives a graph property of the starts over a lower-dimensional set and hence nullity. Making this precise for a general polynomial gradient field is the content of Theorem~\ref{thm:poly}.

\subsection{The theorem on polynomial gradient flows}

The proof of Theorem~\ref{thm:poly} compares positions and finitely many time derivatives. The first scale $h_0$ is the largest expansion rate $\lambda$, and the further scales $h_1,h_2,\ldots$ represent successively larger orders of magnitude of contracting eigenvalues of $DV$. Dividing the $k$th derivative by the product of the first $k$ scales normalizes all entries. The non-oscillation theorem (Theorem~\ref{thm:NO}) gives that membership in every semialgebraic set eventually stabilizes along a solution, and this implies that each scale satisfies $t\,h'/h\to$ a finite limit and that the limiting eigenframes exist. Differentiating the tuple of position and scaled derivatives with respect to position, with the scales held fixed, one finds that along each trajectory the image of this differential converges to a fixed plane.

At a late integer time $T$ one fixes all local coordinates except those in the most expanding subspace, which defines a fibre. Within countably many classes, matching labels and sufficiently close scales keep the scaled differences of two trajectories near a common model plane. For distinct points of one fibre these differences start inside a cone in which their projection onto the most expanding directions grows, and they stay inside while the scales remain close. One then samples the logarithms of the scales at the times $T\exp(kA)$ and records rounded values after subtracting a common linear trend. Equal records keep the scales close between samples. For $A$ large the growth in the number of records is outweighed by the decrease of the diameters of the sets of free coordinates at time $T$, so each fibre is null. Fubini's theorem and the time maps give nullity of the starts.

\subsection{Use of the theorem at a bad limit}

To apply Theorem~\ref{thm:poly} to a solution that converges to a non-minimizing $q$, one must show $\liminf t\lambda>0$. Suppose not. Along a sequence tending to infinity, $\max(0,\lambda)=o(1/t)$. Let $s_0$ be the distance to $q$ and $e=L(W(t))-L(q)$. The non-oscillation theorem gives the power laws $e\asymp s_0a$, $e\asymp s_0^p$ and $t\asymp s_0^{2-p}$ with $p>2$ (Section~\ref{sec:energy}), where $a$ is the gradient norm. Evaluate the product $K$ of the middle residual layers and the residual loss Hessian at the nearby point obtained by setting the fast coordinates to zero while keeping the corrected slow coordinates fixed. Let $\nu$ be the magnitude of the negative part of the least eigenvalue of this Hessian. Along the sequence $\nu=o(e/s_0^2)$, $\nu^2=o(e)$ and $|K|=O(\nu)$. If the differential $dK(q)$ were nonzero, these endpoint estimates would make the term of the residual loss that pairs the residual product with its target $o(e)$, although its contribution to the loss is asymptotic to $e$. Hence $dK(q)=0$.

In this case the first middle layers have product zero at $q$, and so do the last ones, with no layer in common. Each of the two groups has a variation of size $O(s_0)$ that reproduces $K$ to first order, and together they reproduce $K$ to second order. The mixed second derivative of the residual loss in these two variations is asymptotic to $e$. On the other hand, each single layer component of either variation changes $K$ to first order by $O(|K|)$, and since the product is affine in each layer, the Hessian of the residual loss plus $\nu\,\mathrm{Id}$, a positive semidefinite form, has value $o(e)$ on each component. By the Cauchy-Schwarz inequality and summation its mixed value on the two variations is $o(e)$. The two variations have disjoint supports, so the identity term does not contribute, and the mixed second derivative of the residual loss is $o(e)$. This contradiction proves $\liminf t\lambda>0$, and Theorem~\ref{thm:poly} gives nullity of the remaining starts with bad limits. With the strict saddles, which are null by Lemma~\ref{lem:strict}, this proves Theorem~\ref{thm:global}.

\subsection{Exponential rate}

If the limit is Morse-Bott, the gap $f=L-\min L$ satisfies $\dot f=-|\nabla L|^2\le-cf$ near it and both bounds of Theorem~\ref{thm:main} follow. By Theorem~\ref{thm:global} almost every start converges to a global minimizer, so it remains to exclude limits that are not Morse-Bott. Near a global minimizer the weights split into coordinates along the retained singular directions and a residual product $\Psi=\mathcal C_g(y+\mathcal R)$ of the layers, where $y$ consists of free coordinates and the entries of $\mathcal R$ are products of an entrance block, some middle layers and an exit block. All entrance and exit blocks vanish at the limit and at every nearby minimizer with the same prefix and suffix ranks. The minimizer is Morse-Bott exactly when $\mathcal R$ vanishes identically, which gives the rank test, Theorem~\ref{thm:rank}.

Solutions that converge exponentially to minimizers that are not Morse-Bott form a null set, since they are determined, with Lipschitz dependence, by their limit and by their initial components in the directions of positive curvature, and the limits lie in the zero set of a nonzero polynomial in the remaining coordinates. If instead the convergence is slower than exponential, then $|\nabla L|^2=o(f)$ and the other coordinates contribute to the loss only in lower order. Replace the entrance blocks $A$ by $e^\tau A$ and the exit blocks $B$ by $e^{-\tau}B$. This leaves the loss unchanged, and differentiating twice shows that the Hessian of $L$ takes the value $-4f+o(f)$ on the velocity of this curve, whose length is at most a constant times the distance $s$ to the limit. The non-oscillation theorem gives $s^2\le Ctf$, so the largest expansion rate is at least $c/t$, and Theorem~\ref{thm:poly} shows that such starts form a null set. For two layers $\mathcal R=BA$ is a single product, and one rescales with the square root of the time: slow solutions converge to a critical point of a quartic function minus a quadratic form, and the same direction makes differences of two such solutions grow. This needs no non-oscillation theorem and gives the case $N=2$ of Theorem~\ref{thm:main}.

\subsection{Local rates and the example}

For square layers, $X=I$ and an invertible target, the limit is first reduced to a residual network of width $m$, equal to $n$ minus the rank of the limiting product. The cyclic trace inequality $|\nabla\operatorname{tr}(A_k\cdots A_1)|\ge(|\operatorname{tr}(A_k\cdots A_1)|/m)^{1-1/k}$ for $k$ matrices of size $m\times m$, applied to products of residual layers grouped around the $k$ singular layers, gives the estimate $|\nabla L|\ge c|L-L(q)|^{1-1/k}$ of Theorem~\ref{thm:local}, and integrating the two differential inequalities that follow gives the decay rates. The example of Proposition~\ref{prop:poly} is a symmetric solution of scalar layers with an explicit formula.

\section{The assumed theorem}\label{sec:NO}

\begin{theorem}[Non-oscillation~\cite{DJK}, Theorem 1.1]\label{thm:NO}
Let $U\subset\mathbb R^k$ be open, and let $f\in C^1(U,\mathbb R)$ and $A\subset U$ be definable in the same o-minimal structure. If $I$ is an interval with nonempty interior and $\theta\in C^1(I,U)$ solves $\theta'=\nabla f(\theta)$, then $\theta^{-1}(A)$ is a finite union of intervals and points.
\end{theorem}

This is the statement in the scope in which it is used here. It is assumed, not proved. It is a result of the preprint arXiv:2612.33902, whose authors provide a Lean formalization. The finiteness question it answers for gradient trajectories was raised in~\cite{KMP}.

\medskip\noindent\textbf{Where it is used.} Only the semialgebraic case is needed: $f$ is $\pm L$, or the polynomial potential of Theorem~\ref{thm:poly}, and $A$ is a semialgebraic set with real coefficients, on the interval $[0,\infty)$. The semialgebraic sets with real parameters form an o-minimal structure by the Tarski-Seidenberg theorem, in the form proved in Section~\ref{sec:semialg}. Theorem~\ref{thm:NO} therefore gives \emph{tameness} (Section~\ref{sec:tame}): along every solution, membership in each semialgebraic set eventually stabilizes, and every eventually defined semialgebraic scalar observable has an extended limit. Tameness is used in exactly these places.
\begin{itemize}
\item Theorem~\ref{thm:poly} (Appendix~\ref{app:C}), hence every use of Theorem~\ref{thm:poly}.
\item The nullity criterion, the estimates near a bad critical point and the proof of Theorem~\ref{thm:global} for $N\ge3$ (Appendices~\ref{app:D} and~\ref{app:E}), and hence Corollary~\ref{cor:conj}.
\item The part $N\ge3$ of Theorem~\ref{thm:main} (Lemma~\ref{lem:slow} and the end of Appendix~\ref{app:H}).
\end{itemize}
It is not used in Proposition~\ref{prop:basic}, in the statements for $N\le2$ (Theorem~\ref{thm:global}, Theorem~\ref{thm:main}), in Theorem~\ref{thm:rank}, Theorem~\ref{thm:local}, Corollary~\ref{cor:three} and Proposition~\ref{prop:poly}.

For square layers of equal width, $X=I$ and an invertible target, the finiteness property that is needed is also a consequence of~\cite[Corollary 1.3]{DING}, because every solution converges.

\section{Limits and open cases}\label{sec:limits}

\begin{itemize}
\item \emph{Gradient flow only.} The theorems are about gradient flow in continuous time. Gradient descent with a finite step size is not treated here. For three layers and steps under a small-step condition see~\cite{LAIFGD}.
\item \emph{The rate depends on the start.} The constants $C$ and $c$ of Theorem~\ref{thm:main} depend on the start, and no lower bound for $c$ is given. Proposition~\ref{prop:poly} shows that from some exceptional starts convergence to a global minimizer is only polynomial. The null set of starts in Theorems~\ref{thm:main} and~\ref{thm:global} may depend on the data.
\item \emph{The assumption for three or more layers.} For $N\ge3$ the results rest on Theorem~\ref{thm:NO}, which we do not prove. The proofs below that do not use it are marked in Section~\ref{sec:NO}.
\item \emph{No Lean formalization of our proofs.} The authors of~\cite{DJK} provide a Lean formalization of Theorem~\ref{thm:NO}. The proofs given here are written proofs, without a Lean formalization.
\item \emph{Numerical scripts.} Scripts in the folders linear-networks-general-widths, linear-networks-exponential-rate and linear-networks-every-depth of~\cite{LAIFsim} test formulas used here: the reduction of the data, the loss formula in block coordinates and the Hessian formula at constructed bad points, the two variations of Appendix~\ref{app:E} on random products of two to six middle layers, the rank formula and the rank test at all networks of two or three layers with widths up to three and of four layers with widths up to two, the gradient formula, the cyclic trace inequality and the sharpness example of Appendix~\ref{app:F}, and the decay rates along solutions. The scripts do not test the comparison of solutions or the statements about null sets.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text were developed with the help of Claude (Anthropic). The author chose the problem and is responsible for the content.

\hbadness=10000

\appendix
\input{appA}
\input{appB}
\input{appC}
\input{appD}
\input{appE}
\input{appF}
\input{appG}
\input{appH}
\input{appI}
\input{appJ}

\end{document}

%% file: appA.tex
\section{Reduction, basic convergence and tools}\label{app:A}

Throughout the appendices the notation of Section~\ref{sec:setting} is used. Constants $c,C>0$ in local estimates may change from line to line. A \emph{null} set has Lebesgue measure zero.

\subsection{Active variables and minimum value}\label{sec:active}

Set $d=\operatorname{rank}X$. If $d=0$ the loss is constant, equal to $|Y|^2/2$, and every tuple is a stationary global minimizer. Otherwise take an orthogonal matrix $[U\ U']$ with the $d$ columns of $U$ spanning $\operatorname{im}X$. In the orthogonal coordinates $V=W_1U$, $V'=W_1U'$, the variable $V'$ is absent from the loss and remains constant. Define
\[
 Z=U^TX,\quad S=ZZ^T,\quad Q_X=Z^TS^{-1/2},\quad M=YQ_X,\quad
 G=W_N\cdots W_2V .
\]
Empty products are identities, so $G=V$ at depth one. Here $Z$ has full row rank, $S>0$, $Q_X^TQ_X=I$ and $Z=S^{1/2}Q_X^T$. The orthogonal splitting of the columns on the right by $Q_X Q_X^T$ and its complement gives
\begin{equation}\label{eq:loss-split}
 L=c_X+\tfrac12|F-M|^2,\qquad F=GS^{1/2},\qquad
 c_X=\tfrac12|Y(I-Q_XQ_X^T)|^2=\tfrac12(|Y|^2-|M|^2).
\end{equation}

Write $\rho=\operatorname{rank}M$ and $R=\min(\rho,d_1,\ldots,d_{N-1})$. Here $d_0=d$ and $d_i=p_i$ for $i\ge1$. Then
\begin{equation}\label{eq:minval}
 \min L=c_X+\tfrac12\sum_{j>R}\sigma_j(M)^2,
\end{equation}
with singular values in decreasing order, as in the rank approximation formula of Eckart, Young and Mirsky~\cite{EYM}. Indeed the attainable products $F$ are exactly the matrices of rank at most $\min(d,d_1,\ldots,d_N)$. The upper bound on rank follows by composition, and a rank-$k$ singular value decomposition factors through the first $k$ coordinates of each hidden space, with zeros on the other coordinates. Right multiplication of the first factor by $S^{-1/2}$ recovers $V$. For any attainable $F$ let $\Pi_F$ be orthogonal projection onto its image. Then
\[
 |M-F|^2\ge |M|^2-|\Pi_F M|^2,\qquad
 |\Pi_F M|^2=\sum_j\sigma_j(M)^2|\Pi_F u_j|^2
\]
for left singular vectors $u_j$. The coefficients on the positive values lie in $[0,1]$ and sum to at most $R$ by the trace of the projection and the number of positive values. Moving mass to the largest values bounds the sum by $\sum_{j\le R}\sigma_j(M)^2$. Retaining those terms in the singular value decomposition attains equality.

The physical active variables are $B=(V,W_2,\ldots,W_N)$, with Euclidean metric. In algebraic variables $C_1=VS^{1/2}$, $C_i=W_i$ for $i>1$, the product is $F=C_N\cdots C_1$ and the squared line element is
\[
 |dC_1 S^{-1/2}|^2+\sum_{i=2}^N |dC_i|^2 .
\]
In any further coordinates $x$ with physical parametrization $B=\chi(x)$ the metric is $(D\chi)^TD\chi$ and the coordinate velocity is minus its inverse times $\nabla_x(L\circ\chi)$. This follows by the chain rule. In particular criticality is unchanged and at critical points Hessians transform by congruence. A null set of active starts lifts to a null set of all starts by Fubini's theorem and orthogonality.

For $N=1$ the active product $F=VS^{1/2}$ ranges freely. The equation $\dot V=-(VS^{1/2}-M)S^{1/2}$ gives $V(t)-MS^{-1/2}=(V(0)-MS^{-1/2})\exp(-tS)$. This proves Proposition~\ref{prop:basic} and Theorem~\ref{thm:global} in this case, including finite length by exponential decay of the velocity. Henceforth in the network argument $N\ge2$.

\subsection{Proof of Proposition~\ref{prop:basic}}\label{sec:basic}

In physical variables the replacement $(B_i,B_{i+1})\mapsto (D B_i,B_{i+1}D^{-1})$ preserves the product for every invertible $D$. Differentiation at $I$ in an arbitrary direction $A$ gives
\[
 0=\operatorname{tr}\big((B_i(\nabla_i L)^T-(\nabla_{i+1} L)^T B_{i+1})A\big).
\]
The coefficient of $A$ vanishes. Adding its transpose and substituting the flow shows that
\[
 B_{i+1}^TB_{i+1}-B_i B_i^T
\]
is constant for each $i$. Also $\dot L=-|\nabla L|^2$, so $F$ and $G=FS^{-1/2}$ remain bounded.

If $|B|$ were unbounded on the maximal forward interval, take times with $|B|\to\infty$ and a subsequence with $B/|B|\to A$ of norm one. Division of the conserved matrices by $|B|^2$ and of $G$ by $|B|^N$ gives
\[
 A_{i+1}^TA_{i+1}=A_iA_i^T,\qquad A_N\cdots A_1=0.
\]
Taking traces gives equal, positive layer norms. For a unit right singular vector $v_0$ of $A_1$ with singular value $b>0$, $v_1=A_1v_0/b$ is unit and $A_2^TA_2v_1=b^2v_1$. Repetition gives $A_N\cdots A_1v_0=b^Nv_N$ with $|v_N|=1$, a contradiction. Boundedness gives continuation for all forward time by local existence on a neighbourhood of the compact orbit closure.

It remains to prove finite length and convergence. This is done in Section~\ref{sec:finitelength} below, after the semialgebraic tools.

\subsection{Semialgebraic facts}\label{sec:semialg}

We give the details of the semialgebraic tools used below. Sets described by finite Boolean combinations of polynomial sign tests with real coefficients are called semialgebraic, and maps are semialgebraic if their graphs are. For any finite family of polynomials there is a finite cylindrical decomposition into connected smooth semialgebraic cells on which all signs are constant. In one variable split at the real roots of the nonzero polynomials. In each further variable the cells over a base cell are graphs of ordered smooth functions and the open intervals between successive graphs, with the two exterior intervals included. With no graph use the whole line.

To prove this by induction, close the polynomial list under differentiation in the last variable $z$, discarding identically zero polynomials. In the base variables include as tests all coefficients in $z$. Also provide tests fixing the number of distinct complex roots of the product of those members which specialize to nonzero polynomials. There are finitely many possible subsets and degrees, so use the following tests for each possible product and truncation to degree $d'>0$. For a polynomial $P$ of that degree, take all minors of the coefficient matrix of
\[
 (A,B)\longmapsto AP+BP',\qquad \deg A<d'-1,\quad \deg B<d',
\]
where the prime denotes $z$ differentiation. The nullity is $\deg G$ for $G=\gcd(P,P')$, since after division by $G$ the two factors are coprime and kernel pairs are multiples of $(P'/G,-P/G)$ by polynomials of degree less than $\deg G$. Thus the rank fixes $d'-\deg G$, the number of distinct complex roots. Constant products need no tests.

Apply induction to these base tests. On a base cell the nonzero members and their degrees are fixed. Near any point of the cell, disjoint small discs about the distinct product roots contain the same numbers of roots with multiplicities as at the point, for each nonzero member. Indeed after making the polynomials monic their coefficients vary continuously, and their roots are locally bounded by one plus the maximum modulus of the lower coefficients, by the geometric sum bound. Along a converging sequence a subsequence of all the roots therefore converges, and factorization gives exactly the limiting multiset. The fixed number of distinct product roots now forces a single distinct root in each disc. Thus coincidences and multiplicities persist locally. Real roots stay real by conjugation and nonreal roots stay off the real axis locally. A real root of multiplicity $a$ in the product is a simple root of its $(a-1)$st derivative, so the implicit function theorem makes it smooth on the cell. Connectedness gives a fixed ordered list of real roots on that cell, and all signs are constant on the graphs and intervening strips. These new cells are connected by lifting paths in the base to graphs or to interior sections of strips and using vertical segments.

They are semialgebraic already by their signs over the base cell. Indeed on a line each prescribed sign list for a polynomial and all its derivatives defines an interval, possibly empty or a point. Induct from the highest derivative, since on an interval with fixed derivative sign the next lower derivative is monotone. Intersect these intervals for all polynomials. Distinct cells in a fibre cannot have the same signs, since at each dividing root a nonzero polynomial vanishes and is nonzero on the adjacent intervals. This completes the induction.

Thus projection is semialgebraic by taking the union of the corresponding base cells. Together with complementation this eliminates real quantifiers. In particular closure and derivatives wherever defined are semialgebraic by their limit formulas. Decomposing graphs with arguments first makes finitely many given semialgebraic maps smooth on a common decomposition of their domain, since single-valuedness allows only graph steps in the output variables. One-variable maps are piecewise monotone by splitting also at changes of derivative sign.

A semialgebraic family of nonempty fibres admits a semialgebraic selection. In a cylindrical decomposition choose the first available cell over each base cell and use graph values or interior points of intervals successively, taking midpoints for finite bounds, a distance one from a sole finite bound and zero on the whole line.

Each cell is a smooth graph over an open set in its free coordinates, the variables introduced by interval steps. Its dimension is their number. The largest cell dimension of a nonempty semialgebraic set equals the largest number of coordinates onto which its projection has interior. Indeed projections into higher dimensions are null by countably many local Lipschitz parametrizations and ball coverings. In particular a semialgebraic set of empty interior is null. For a semialgebraic set of dimension $k$ its frontier, meaning the closure minus the set, has dimension less than $k$. This is immediate for a finite set. Otherwise, if the frontier projects onto a set with interior in $k$ coordinates, decompose with those coordinates first, compatibly with the set and its frontier. The projected frontier contains an open base cell of dimension $k$. Over that cell the original set is a finite union of continuous graphs, possibly empty, since any further interval step would increase dimension. It is relatively closed over this open cell, a contradiction.

\subsection{Finite length and completion of Proposition~\ref{prop:basic}}\label{sec:finitelength}

\begin{lemma}[power comparison]\label{lem:power}
Any positive semialgebraic function $E_1$ on an interval $(0,r_*)$ satisfies $E_1(r)\asymp r^p$ as $r\downarrow0$ for some rational $p$.
\end{lemma}

\begin{proof}
Its graph has empty interior and is described by a Boolean combination of sign tests on finitely many nonzero polynomials. At every graph point some test polynomial must vanish, since otherwise the signs would persist on an open neighbourhood. Their product therefore gives a nonzero polynomial relation
\[
 \sum_{i,j} c_{ij}r^i E_1(r)^j=0 .
\]
Combine like terms and omit zero coefficients. Among the finitely many terms the largest absolute value is at most the sum of all the others. Thus the two largest absolute values are comparable, with ratio at most the number of terms minus one. Their indices can be fixed for all sufficiently small $r>0$ by breaking ties in a fixed order and using that semialgebraic subsets of the line are finite unions of intervals and points. The indices have distinct exponents of $E_1$, since distinct powers of $r$ alone cannot be comparable at zero. Dividing the two monomials now gives the claimed power comparison.
\end{proof}

Let $L_\infty$ be the limiting loss of a bounded solution. A stationary trajectory already has the asserted properties. Otherwise $e=L-L_\infty$ decreases strictly to zero by uniqueness. On a closed ball containing the trajectory, minimize $|\nabla L|$ at each level $L=L_\infty+r$ for small $r>0$. These levels are nonempty there. Choose minimizers $w(r)$ semialgebraically by compactness, quantifier elimination and selection. After decreasing the interval the coordinates are $C^1$ and monotone, so $\int_0^{r_*}|w'|\,dr<\infty$ by boundedness. Differentiation gives
\[
 1=\langle\nabla L(w(r)),w'(r)\rangle\le |\nabla L(w(r))|\,|w'(r)|.
\]
The minimum is therefore positive and is comparable to $r^\theta$ by Lemma~\ref{lem:power}. Boundedness gives $\theta\ge0$ and integrability of its reciprocal gives $\theta<1$. Hence on the tail, with $a=|\nabla L|$,
\begin{equation}\label{eq:lojasiewicz}
 a\ge c e^\theta,\qquad
 -(e^{1-\theta})'=(1-\theta)e^{-\theta}a^2\ge c(1-\theta)a .
\end{equation}
The remaining length is finite, so the trajectory converges. Its limit is critical since otherwise the speed would be bounded below there. Reinstating $V'$ preserves both conclusions. This completes the proof of Proposition~\ref{prop:basic}. \hfill$\square$

\subsection{Flow and measure}\label{sec:flowmeasure}

From now on $W$ denotes the active physical tuple and the active input width is $d$. A critical point above the minimum is called \emph{bad}. A \emph{strict saddle} is a critical point with a negative Hessian eigenvalue. The active loss is a nonconstant polynomial, since products of arbitrarily large norm occur. Stationary starts lie in the zero set of a nonzero partial derivative and are null.

Each time map $\Phi_t$ is a smooth diffeomorphism onto an open image by uniqueness, smooth dependence and local backward solution along each finite orbit segment. Its inverse, like a smooth change of coordinates, is Lipschitz on a countable cover by small balls. Thus null sets have null preimages. For a general polynomial field the same holds on the open domain of existence up to the indicated time.

\begin{lemma}[strict saddles]\label{lem:strict}
The starts whose solution converges to a strict saddle form a null set.
\end{lemma}

\begin{proof}
At a strict saddle $q$ split the space into the top eigenspace of $-D^2 L(q)$, of eigenvalue $\mu>0$, and its orthogonal complement with eigenvalues at most $\mu'<\mu$. If the complement is empty take $\mu'=0$. In a sufficiently small ball the difference $(p,z)$ of two solutions in this splitting satisfies
\[
 (p,z)'=-D^2 L(q)(p,z)+r,\qquad |r|\le\epsilon|(p,z)|,
\]
by integration along the joining segment, with $4\epsilon<\min(\mu,\mu-\mu')$. For distinct solutions with $|z|\le |p|$, one has $(|p|)'\ge(\mu-2\epsilon)|p|$ and at $|z|=|p|$ one has $(|z|)'\le(\mu'+2\epsilon)|p|$. Thus the cone is forward invariant during residence in the ball and its exponential growth precludes indefinite residence of both solutions. Points staying forever therefore form a subset of a Lipschitz graph over the complement, since $|p|<|z|$ for every distinct pair. This is null by ball coverings in the lower dimensional domain. Take a countable subcover of the strict saddles by the corresponding half-radius balls. Convergence puts an integer tail in a larger ball, so the integer-time preimages of these null sets suffice.
\end{proof}

\subsection{Tameness}\label{sec:tame}

Apply the non-oscillation theorem (Theorem~\ref{thm:NO}) to the polynomial $-L$ on the entire physical space, or to the potential of Theorem~\ref{thm:poly} on $\mathbb R^n$, with semialgebraic sets and interval $[0,\infty)$. The semialgebraic sets with real parameters form an o-minimal structure by projection and the one-variable description above. Thus membership in every semialgebraic set eventually stabilizes. We call this property \emph{tameness}. An eventually defined semialgebraic scalar observable has an extended limit, since otherwise a rational level strictly between its lower and upper limits would violate stabilization. This applies also to derivatives along the field wherever the observable is smooth and semialgebraic, by the difference quotient definition and quantifier elimination.

%% file: appB.tex
\section{Coordinates near a critical point}\label{app:B}

We work in the active variables of Section~\ref{sec:active}, with the data $F=C_N\cdots C_1$, $M$, $S$ and $\rho=\operatorname{rank}M$ defined there.

\subsection{Retained singular values}\label{sec:retained}

Work first in algebraic variables. Let $\Pi$ project orthogonally onto the image of $C_N\cdots C_2$ and $\Theta$ onto the row space of $C_{N-1}\cdots C_1$. The first and last partial derivatives at a critical point give
\[
 (C_N\cdots C_2)^T(F-M)=0,\qquad
 (F-M)(C_{N-1}\cdots C_1)^T=0.
\]
Since $\Pi F=F=F\Theta$, these equations yield $F=\Pi M=M\Theta$. In particular $M=0$ implies that every critical point minimizes. Also $\Pi MM^T=M\Theta M^T$ is symmetric, so $\Pi$ commutes with $MM^T$. On each positive eigenspace of $MM^T$ choose an orthonormal basis diagonalizing $\Pi$. Pair each vector $u$ there with $M^Tu/\sigma$ for eigenvalue $\sigma^2$, and complete on the null spaces. In these bases at the point in question
\begin{equation}\label{eq:block-form}
 F_*=\operatorname{diag}(\Lambda,0),\qquad
 M=\operatorname{diag}(\Lambda,T),\qquad T=\operatorname{diag}(D,0).
\end{equation}
Here $\Lambda=\operatorname{diag}(s_1,\ldots,s_r)$ lists the retained positive singular values, $r=\operatorname{rank}F_*$, and $D=\operatorname{diag}(t_1,\ldots,t_m)$ lists the omitted positive values, $m=\rho-r$. Zero blocks may be rectangular. At a bad point $m>0$. The letter $T$ denotes the residual target throughout.

\subsection{Product coordinates}\label{sec:productcoords}

The following construction gives product coordinates for rectangular layers and arbitrary depth. Write $b_0=d-r$ and $b_i=d_i-r$ for $i\ge1$. Suppose first $r>0$. Each prefix $\mathcal F_i=C_i\cdots C_1$ is injective on the retained input space at the centre, since the final product is injective there. At each hidden vertex choose an orthonormal basis starting with a basis of its image under the prefix. Each layer then takes the first $r$ coordinates isomorphically to the next first $r$ coordinates. All layer and prefix leading blocks are invertible and their lower left blocks vanish at the centre.

For any of these matrices $B$ write
\[
 B=\begin{pmatrix}I&0\\ \gamma_B&I\end{pmatrix}
 \begin{pmatrix}A_B&0\\0&\Delta_B\end{pmatrix}
 \begin{pmatrix}I&\beta_B\\0&I\end{pmatrix}.
\]
The coordinates are $A_B=B_{11}$, $\gamma_B=B_{21}A_B^{-1}$, $\beta_B=A_B^{-1}B_{12}$ and $\Delta_B=B_{22}-B_{21}A_B^{-1}B_{12}$. Use subscript $i$ for a layer. In multiplying layer $i$ by $\mathcal F_{i-1}$ the inner triangular factors give
\[
 \begin{pmatrix}I+\beta_i\gamma&\beta_i\\ \gamma&I\end{pmatrix},
 \qquad \gamma=\gamma_{\mathcal F_{i-1}} .
\]
Its lower Schur complement is $I-\gamma(I+\beta_i\gamma)^{-1}\beta_i=(I+\gamma\beta_i)^{-1}$ by multiplication. All inverses exist near the centre since $\gamma=0$ there. Outer lower and upper unit triangular factors leave the complement unchanged, and the block diagonals multiply it on the left and right by their lower blocks, as follows by substitution in the formula for $\Delta_B$. Thus
\begin{equation}\label{eq:Xi}
 X_1=\Delta_1,\qquad X_i=\Delta_i(I+\gamma_{\mathcal F_{i-1}}\beta_i)^{-1}\quad(i>1),
 \qquad \Delta_F=\Psi=X_N\cdots X_1.
\end{equation}
The $X_i$ are independent matrix coordinates of sizes $b_i\times b_{i-1}$. In detail, retain as $z$ all $A_i,\beta_i,\gamma_i$ except $A_N,\beta_1,\gamma_N$, replacing those three by
\[
 u=(u_{11},u_{12},u_{21})=(F_{11}-\Lambda,F_{12},F_{21}).
\]
Starting with $\Delta_1=X_1$, recover $\Delta_i=X_i(I+\gamma_{\mathcal F_{i-1}}\beta_i)$ in order. The rightmost upper triangular factor containing $\beta_1$ leaves the first $r$ columns unchanged, so the prefix slopes used here are known without it. Neither $A_N$ nor $\gamma_N$ occurs in them. Now
\[
 F_{11}=A_N(I+\beta_N\gamma_{\mathcal F_{N-1}})A_{\mathcal F_{N-1}}
\]
determines $A_N$. With the two outer triangular factors removed let the resulting product be $F^0$. Then $F^0_{11}=F_{11}$ and
\[
 F_{12}=F^0_{12}+F_{11}\beta_1,\qquad
 F_{21}=F^0_{21}+\gamma_N F_{11}
\]
determine the remaining coordinates. This proves rational local invertibility. It gives the identity
\begin{equation}\label{eq:loss-chart}
 L-c_X=\tfrac12|u|^2+\tfrac12|\Psi+w(u)-T|^2,\qquad
 w(u)=u_{21}(\Lambda+u_{11})^{-1}u_{12}.
\end{equation}
For $r=0$ take $X_i=C_i$ in the chosen bases and omit $u,z,w$.

\subsection{The slice at tied singular values}\label{sec:slice}

At the centre $u=0$, $\Psi=0$. Since $Dw(0)=0$, the $u$ Hessian consists of individual squares and the forms
\begin{equation}\label{eq:pairforms}
 x^2+y^2-2(t_j/s_i)xy,\qquad x=(u_{21})_{ji},\quad y=(u_{12})_{ij}.
\end{equation}
Indeed the quadratic contribution from the target is $-\langle T,u_{21}\Lambda^{-1}u_{12}\rangle$ in the loss. A pair with $t_j>s_i$ gives a strict saddle. At a bad point with positive semidefinite Hessian, therefore, all retained values dominate all omitted ones. If $r=R$ the minimum formula~\eqref{eq:minval} would give equality with the minimum. Thus $r<R$ and every $b_i$ is positive.

From here on the centre is a bad critical point whose Hessian is positive semidefinite, so $m>0$ and every $b_i>0$. Appendix~\ref{app:G} uses at a global minimizer only the block forms~\eqref{eq:block-form} of $F_*$ and $M$ and the slice construction for tied values that follows. For each tie $t_j=s_i$ impose $x+y=0$ and use the induced Euclidean structure on this subspace of $u$. Introduce one parameter $\theta_{ji}$ for each such pair. On the input and output spaces separately form skew matrices $B_{\rm in},B_{\rm out}$ with entries $(r+j,i)$ equal to $\theta_{ji}$, opposite entries $-\theta_{ji}$ and all others zero. Put
\[
 O(B)=(I+B/2)(I-B/2)^{-1}.
\]
These matrices are orthogonal, with differential $B$ at zero in direction $B$. Since $B_{\rm out}M=MB_{\rm in}$, the corresponding $O_{\rm out},O_{\rm in}$ satisfy $O_{\rm out}MO_{\rm in}^T=M$. From a point of the slice form the tuple with last factor $O_{\rm out}C_N$ and first factor $C_1 O_{\rm in}^T$, leaving the others unchanged. This preserves the algebraic loss. Its product variation at the centre is $B_{\rm out}F_*-F_*B_{\rm in}$, giving $s_i\theta_{ji}$ in both entries of each tied pair. Thus the missing half-sums have an invertible diagonal derivative in the new parameters. The slice tangent space is exactly the kernel of their differential. The inverse function theorem now gives coordinates with $\theta$ adjoined to $z$. The loss formula~\eqref{eq:loss-chart} uses the slice representative.

These charts are Nash, meaning analytic with semialgebraic graph. The parametrizations are rational on small boxes, and the graph of a local inverse is obtained by interchanging coordinates on such a graph. The resulting metric is the one in Section~\ref{sec:active} with all basis changes, rotations and the first-layer transformation included in $\chi$. No invariance of this metric under the slice rotations is required.

The restricted $u$ Hessian is positive definite at the centre and uniformly so after shrinking. Since $L_u(0,z,X_1,\ldots,X_N)=0$ identically, integration of $L_{uu}$ on the segment from $0$ to $u$ gives $\langle L_u,u\rangle\ge c|u|^2$ for some $c>0$. Every nearby critical point has $u=0$, and its residual tuple is critical for $\tfrac12|\Psi-T|^2$. The endpoint argument of Section~\ref{sec:retained} with $T$ in place of $M$ gives either $\Psi=0$ or $|\Psi|\ge\min_j t_j$. Shrinking excludes the latter. In particular all these critical points have the same loss.

\subsection{Residual Hessian}\label{sec:residual}

Use the block notation
\[
 X_1=[A\ P],\qquad X_N=\begin{pmatrix}J\\H\end{pmatrix},\qquad
 K=X_{N-1}\cdots X_2,\qquad
 f_0=\tfrac12|X_N K X_1|^2-\operatorname{tr}(ADJK).
\]
Here $A$ has $m$ columns and $J$ has $m$ rows. The remaining columns and rows correspond to null spaces of $T$. At $u=0$ the excess over the central value is $f_0$. Write
\[
 L_i=X_{N-1}\cdots X_{i+1},\qquad R_i=X_{i-1}\cdots X_2,\qquad
 K_i[B]=L_i B R_i,\quad 2\le i\le N-1,
\]
using identity empty products. In particular $K=I_{b_1}$ for $N=2$. Write $K_{ij}$ for replacement of two distinct slots by their variations. (The symbols $A,P,J,H,K,L_i,R_i$ have this meaning in Appendices~\ref{app:B}, \ref{app:D} and~\ref{app:E}; in Appendix~\ref{app:G} the symbols $A_i,B_j'$, $\mathsf K_i$ and $\mathcal R$ are used for other objects.)

\begin{lemma}\label{lem:psd}
In this chart, centred at a bad critical point, the positive semidefinite critical points are given by $u=0$ and
\[
 K=0,\qquad J K_i=0,\qquad K_i A=0,\qquad
 \operatorname{tr}(ADJ K_{ij})=0
\]
for all variations. At such points the quadratic form of $D^2 f_0$ is $|H\,dK\,P|^2$.
\end{lemma}

\begin{proof}
At a critical point $\Psi=0$. In variations $j$ of $J$ and $a_1$ of $A$ the Hessian is
\[
 |jKX_1|^2+|X_N K a_1|^2-2\langle D,jK a_1\rangle .
\]
Indeed the endpoint equations $(X_NK)^TT=0$ and $T(KX_1)^T=0$ give $JK=0$ and $KA=0$ by invertibility of $D$. Thus the two first product variations vanish on the leading rectangle, the only block where their supports could intersect.

In a positive semidefinite form every vector of zero quadratic value pairs to zero with every vector, by testing all scalar multiples. In fact nonnegativity of the quadratic polynomial on any line gives the Cauchy-Schwarz inequality for the form by its discriminant, with the linear case forcing the mixed coefficient to vanish. Thus $jKX_1=0$ implies $\langle D,jK a_1\rangle=0$ for every $a_1$, hence $jK=0$. Testing individual rows gives $\operatorname{im}(KX_1)=\operatorname{im}K$. Since $\Psi=0$, this yields $X_NK=0$. Now every $a_1$ has zero pure value, so the mixed pairing vanishes identically, forcing $K=0$.

All endpoint variations now have zero pure value. Pairing them with middle variations gives $JK_i=0$ and $K_iA=0$, since the Gram terms vanish and $D$ is invertible. For $i<j$, if either slot differential is identically zero, that slot has zero pure value and zero Gram pairing, forcing the mixed trace to vanish. Otherwise $L_i\ne0$, so $L_i B R_i A=0$ for every $B$ implies $R_iA=0$ by mapping any nonzero column to a vector outside $\ker L_i$. This kills $K_{ij}A$ as well.

Conversely the identities give zero product, zero trace differential and zero trace Hessian. Only the squared norm of the product differential remains, supported on the lower right block $H\,dK\,P$. The $u$ block is positive definite with zero mixed derivatives on $u=0$, and $z$ is passive. This proves the assertion.
\end{proof}

For $N=2$ this would force $I_{b_1}=0$ with $b_1>0$. Thus every bad critical point at depth two is a strict saddle. By Proposition~\ref{prop:basic} and Lemma~\ref{lem:strict}, Theorem~\ref{thm:global} follows in this case. In the remaining network argument $N\ge3$.

%% file: appC.tex
\section{Proof of Theorem~\ref{thm:poly}: polynomial gradient flows}\label{app:C}

All notation in this appendix is local to the polynomial field $V$ and independent of the network notation of the other appendices. The non-oscillation theorem (Theorem~\ref{thm:NO}) is assumed. By tameness (Section~\ref{sec:tame}), membership in every semialgebraic set stabilizes along a solution of $x'=V(x)$, and every eventually defined semialgebraic scalar observable has an extended limit. Fix a bounded solution in Theorem~\ref{thm:poly} and a rational $b>0$ such that $t\lambda(x(t))\ge b$ eventually.

\subsection{Scales on a single trajectory}

For a semialgebraic observable $\varphi$ and a fixed finite order $k$, use a finite $C^{k+1}$ semialgebraic cell decomposition on which $\varphi$ is $C^{k+1}$ on each cell. By tameness the solution eventually lies in one cell. Write it as a graph $x=\iota(u)$ over its free coordinates $u=\pi x$ on an open set. This is possible successively by the graph and interval description of cells. On this tail,
\[
 \frac{d}{dt}\varphi(x(t))=D(\varphi\circ\iota)(u)\,\pi V(\iota(u)).
\]
The right hand side is semialgebraic in $u$ by the limit definition of the derivative. Iteration gives all derivatives through order $k+1$ as semialgebraic observables on the cell. This includes a point cell with constant observables. Thus each derivative through order $k$ eventually has fixed sign, including possible vanishing, and is monotone, by stabilization of the sign of the next derivative. These statements require only a fixed finite number of derivatives at a time.

Order the eigenvalues of the symmetric matrix $DV$ decreasingly, with repetitions. Both the ordered list and a choice of orthogonal eigenvector matrix $Q$ are semialgebraic. Indeed impose $Q^TQ=I$, $Q^T DV Q=\Lambda$ diagonal and the order inequalities. Projection gives the unique list and semialgebraic selection gives a frame, for instance the lexicographically least one in each compact fibre. Tameness gives a limiting orthogonal frame $Q_\infty$. The cell argument applies to every entry, including on a cell of repeated eigenvalues.

Set $h_0=\lambda$. For every eigenvalue the ratio to $h_0$ has an extended limit bounded above by one. Put the eigenvalues with finite limits in group zero. The others have ratio tending to $-\infty$ and are eventually negative. Between any two of their magnitudes the ratio tends to zero, to a strictly positive finite number or to infinity. The middle alternative is an equivalence relation by multiplication of ratios. The other alternatives totally order the classes by asymptotic magnitude, independently of representatives. Number them $1,\ldots,m$ in increasing order and take $h_i$ to be the absolute value of the first eigenvalue in class $i$. Thus the scales are fixed semialgebraic functions of position once the indices have been specified. On a tail,
\[
 h_i\ge b/t,\qquad h_{i-1}/h_i\longrightarrow0\quad(1\le i\le m),
 \qquad t h_i\longrightarrow\infty\quad(i>0).
\]
All scales are bounded by boundedness of the trajectory and continuity of $DV$. Write $\Lambda_i$ for the diagonal block in group $i$, and $Q_i$ for the corresponding columns. Write $h(t)=(h_i(x(t)))_{i=0}^m$, abbreviating its entries by $h_i(t)$. Let $E_i=\operatorname{im}Q_{\infty,i}$ and let $B_i$ act on $E_i$ with matrix $\lim\Lambda_i/h_i$ in that basis. These limits exist entrywise. The top eigenvalue of $B_0$ is one, and $B_i$ is negative definite for $i>0$.

For each $i$, $t h_i'/h_i$ has a finite limit. This holds with limit zero if $h_i$ is eventually constant. Otherwise $h_i'$ eventually has strict sign. Put $\varphi_i=h_i/h_i'$. Its derivative $1-h_i h_i''/(h_i')^2$ has an extended limit by the cell argument. Integration and division by $t$ give the same limit for $\varphi_i/t$, since the average of a function tending to a finite or infinite limit tends to that limit. If this were zero then $|h_i'/h_i|\ge2/t$ eventually. Integration with fixed sign gives either $h_i\ge c t^2$ or $h_i\le C t^{-2}$, both impossible. Taking reciprocals now gives the assertion, including zero for an infinite limit of $\varphi_i/t$.

In particular $|h_i'/h_i|\le C/t$, so integration gives $2^{-C}\le h_i(u)/h_i(t)\le 2^C$ for $t/2\le u\le2t$ at large $t$. For each fixed $r\ge1$ we have
\begin{equation}\label{eq:c9}
 Q^{(r)}=o(t^{-r}),\qquad \Lambda_i^{(r)}=O(h_i t^{-r}),\qquad
 x^{(r)}=o(t^{-r}).
\end{equation}

Indeed $Q,x$ have convergent entries by boundedness and tameness. For an entry $\varphi$ of any of the three arrays use the interval $[t/2,t]$ if $|\varphi^{(r)}|$ is nonincreasing and $[t,2t]$ otherwise. On the chosen interval $[a_*,b_*]$ the derivative has fixed sign and magnitude at least its value in modulus at $t$. Thus
\[
 |\varphi^{(r)}(t)|\le (2/t)|\varphi^{(r-1)}(b_*)-\varphi^{(r-1)}(a_*)|.
\]
For $r=1$ the difference is $o(1)$ for $Q,x$ and $O(h_i(t))$ for $\Lambda_i$. For $r>1$ the preceding order bounds the difference by $o(t^{1-r})$ and $O(h_i(t)t^{1-r})$ respectively, proving~\eqref{eq:c9} by induction.

\subsection{Differentials of the time derivatives}

Put $J_0(x)=x$, $J_{k+1}=DJ_k\,V$, so $J_k(x(t))=x^{(k)}(t)$. Define
\[
 c_0=1,\qquad c_{k+1}=c_k h_k\quad(0\le k\le m).
\]
For fixed positive scales $g=(g_0,\ldots,g_m)$ let $d_0=1$, $d_{k+1}=d_k g_k$, and form
\[
 \mathcal J_g(x)=(J_k(x)/d_k)_{k=0}^{m+1}.
\]
The differential in $x$ always holds $g$ fixed. We claim that along the trajectory, with $g=h(t)$, the image of this differential converges to the $n$-plane
\begin{equation}\label{eq:c10}
 \mathcal P=\{w:\ w_0=a_0,\quad w_{i+1}=B_i a_i+a_{i+1}
 \ (0\le i\le m),\quad a_i\in E_i\ (0\le i\le m),\quad a_{m+1}=0\}.
\end{equation}
For $m=0$ the two entries are $a_0,B_0a_0$.

Take any sequence of times tending to infinity and at each chosen time a unit vector in the differential image. Let $y$ solve $y'=DV(x(t))y$ locally with value at that time equal to the zeroth entry of the vector. The identity $y^{(k)}=DJ_k(x(t))y$ follows from the case $k=0$ by differentiating,
\[
 (DJ_k(x)y)'=D^2J_k(x)[V(x),y]+DJ_k(x)DV(x)y=DJ_{k+1}(x)y.
\]
Thus the entries of the vector are $y^{(k)}/c_k$ and $|y^{(k)}|\le c_k$ at the chosen time for $0\le k\le m+1$. All estimates involving $y$ below are at these times and are uniform in the unit vectors. Put $z=Q^T y$. By the product rule
\[
 \frac{z^{(k)}}{c_k}-Q^T\frac{y^{(k)}}{c_k}
 =\sum_{r=1}^k \binom{k}{r}(Q^{(r)})^T\frac{y^{(k-r)}}{c_k}=o(1),
\]
since $c_{k-r}/c_k\le(t/b)^r$ and~\eqref{eq:c9} applies. In particular $z^{(k)}=O(c_k)$. In the moving frame
\[
 z'=(\Lambda+\Omega)z,\qquad \Omega=(Q^T)'Q,\qquad
 \Omega^{(r)}=\sum_{a=0}^r \binom{r}{a}(Q^{(a+1)})^T Q^{(r-a)}
 =o(t^{-1-r})
\]
by~\eqref{eq:c9} and boundedness of $Q$. For the group components $z_i$, and $0\le k\le m$, the full remainder after the leading term is
\[
 z_i^{(k+1)}-\Lambda_i z_i^{(k)}
 =\sum_{r=1}^k \binom{k}{r}\Lambda_i^{(r)} z_i^{(k-r)}
 +\sum_{r=0}^k \binom{k}{r}(\Omega^{(r)}z^{(k-r)})_i .
\]
Each term in the second sum is $o(t^{-1-r}c_{k-r})=o(c_k/t)$. We claim
\begin{equation}\label{eq:c11}
 z_i^{(k+1)}=\Lambda_i z_i^{(k)}
       +o\big(c_k\max(h_i,h_k)\big).
\end{equation}

For $k=0$ the first sum is empty and $1/t\le h_0/b$. Also $z'=O(h_0)$, so $\Lambda_i z_i=O(h_0)$ and $z_i=O(h_0/h_i)=o(1)$ for $i>0$, using bounded inverses of $\Lambda_i/h_i$. For $k=1$ (when $m\ge1$), $\Lambda_i' z_i=o(h_i/t)=o(c_1 h_i)$ for $i>0$ since $c_1=h_0$. For $i=0$ it is $O(h_0/t)=o(c_1h_1)$ since $t h_1\to\infty$. For $2\le k\le m$ every term in the first sum is $O(h_i t^{-r}c_{k-r})=o(h_i c_k)$, because
\[
 \frac{t^{-r}c_{k-r}}{c_k}
 =\prod_{a=k-r}^{k-1}(t h_a)^{-1}
 \le b^{1-r}(t h_{k-1})^{-1}\longrightarrow0.
\]
This proves~\eqref{eq:c11}.

If $i>k$, division by $c_k h_i$ makes the left side of~\eqref{eq:c11} $O(h_k/h_i)=o(1)$, so $z_i^{(k)}/c_k\to0$ by invertibility of the limiting normalized block. If $i<k$, division by $c_{k+1}$ gives $z_i^{(k+1)}/c_{k+1}=O(h_i/h_k)+o(1)\to0$. For $i=k$ it gives
\[
 z_k^{(k+1)}/c_{k+1}=(\Lambda_k/h_k)z_k^{(k)}/c_k+o(1).
\]
Pass to a convergent subsequence of the unit vectors, with limit $w$. Since $Q\to Q_\infty$, the normalized $z_i^{(k)}$ tend to $Q_{\infty,i}^T w_k$. The only possible groups in entry $k$ are $k-1,k$ within the index range. Writing $a_i=\pi_{E_i}w_i$ with $\pi$ denoting orthogonal projection, the last relation identifies the group $k$ part of $w_{k+1}$ as $B_k a_k$. This is precisely~\eqref{eq:c10}. The image has dimension $n$ by its zeroth component and~\eqref{eq:c10} has dimension $n$ since projection recovers all $a_i$. Every sequence admits a subsequence of orthonormal image bases converging to an orthonormal basis of~\eqref{eq:c10}. Hence the orthogonal projectors converge in operator norm.

\subsection{A comparison for scaled graphs}

\begin{lemma}[comparison]\label{lem:comparison}
Fix a bound $R_\circ\ge1$ on $|\mathcal J_g(x)|$ and a tolerance $\epsilon>0$. There is $\delta>0$ such that for any orthogonal projector $P$ on the space of tuples there are finite-valued semialgebraic labels of $(x,g)$ with this property. Require
\begin{equation}\label{eq:c12}
 |\mathcal J_g(x)|\le R_\circ,\qquad |(J_1,\ldots,J_{m+1})(x)|<\delta,\qquad
 |(I-P)D_x\mathcal J_g(x)v|\le\delta |D_x\mathcal J_g(x)v|
 \quad\text{for all }v.
\end{equation}
If both points satisfy~\eqref{eq:c12} and have equal labels at the same $g$, then
\begin{equation}\label{eq:c13}
 |(I-P)(\mathcal J_g(x)-\mathcal J_g(\bar x))|
 \le\epsilon|\mathcal J_g(x)-\mathcal J_g(\bar x)|.
\end{equation}
\end{lemma}

\begin{proof}
A bounded semialgebraic set $\mathcal Z$ admits a finite semialgebraic partition such that points in one piece can be joined in $\overline{\mathcal Z}$ by a path of length at most $K_0$ times their distance. To prove this, induct on dimension, using singletons in dimension zero. Up to lower dimensional pieces a set of dimension $k$ splits into $C^1$ graphs over bounded open coordinate domains in $\mathbb R^k$ with bounded derivative. Indeed on smooth cells choose the coordinate projection maximizing the absolute $k$-minor of an orthonormal tangent frame, breaking ties in a fixed order. The choice is semialgebraic and frame independent. The sum of squared minors is one, so the chosen minor is uniformly bounded away from zero. Since all singular values of the projection on the tangent space are at most one, the smallest is bounded below. For each choice the fibres are discrete by local invertibility and hence finite. A cylindrical $C^1$ cell decomposition over the projected coordinates makes the projection injective on each piece. Each piece of dimension $k$ is then the graph of a $C^1$ semialgebraic function over a bounded open subset of $\mathbb R^k$. Its derivative is bounded by the reciprocal of the lower bound for the smallest singular value of the projection on the tangent space.

For a graph over $U$ lift the segment from each $x\in U$ to a nearest boundary point, choosing the lexicographically first minimizer on the compact boundary. Up to its endpoint the segment is in $U$. Its lift has length at most $C'\operatorname{dist}(x,\partial U)$ for a fixed slope factor $C'$, hence has an endpoint in the graph frontier, semialgebraically dependent on $x$ by the limit formula. Partition according to the inductive partition of this lower dimensional frontier. For two lifts in one piece, if $|x-y|<\operatorname{dist}(x,\partial U)$ use the direct lifted segment. Otherwise the two distances to the boundary are at most $|x-y|$ and $2|x-y|$. The two lifts to the frontier then have total length at most $3C'|x-y|$, and their endpoints are separated by at most $1+3C'$ times the distance of the original lifts. If the frontier constant is $K_1$, the concatenation has length at most $[3C'+K_1(1+3C')]$ times the original distance and stays in the closure of the graph. Taking the maximum over these bounds, the direct segment bounds and the inductive bounds for the lower dimensional pieces proves the path assertion.

Use independent multipliers $u=(u_1,\ldots,u_{m+1})$ and write
\[
 F_u(x)=(x,u_1J_1(x),\ldots,u_{m+1}J_{m+1}(x)).
\]
In the product of Euclidean spaces, with Frobenius norm on the matrix coordinate, take the auxiliary set of tuples
\[
 Z=(F_u(x),u,C,CP)
\]
where $u_k>0$, $C>1$, $P=P^T=P^2$, and
\[
 |F_u(x)|\le R_\circ,\quad |(J_1,\ldots,J_{m+1})(x)|<1/C,\quad
 |(I-P)D_xF_u(x)v|\le C^{-1}|D_xF_u(x)v|\quad\text{for all }v.
\]
This set is semialgebraic by quantifier elimination. Invert by $\mathcal I(Z)=Z/|Z|^2$. The image is bounded since $|Z|\ge C>1$. Apply the path assertion to the whole image, obtaining a partition and $K_0\ge1$ before fixing any $C,P$. Set $C_R=64K_0R_\circ$. Choose an integer $C$ so that
\[
 C>\max(2,32K_0 R_\circ,1/\epsilon),\qquad
 8K_0\big((2+C_R)(1+2/C)+2\big)/C<\epsilon,
 \qquad \delta=1/C .
\]
For each fixed $P$ substitute $u_k=1/d_k$ and label a qualifying $(x,g)$ by the piece containing $\mathcal I(Z)$, with one dummy value elsewhere. These tests are semialgebraic.

For two qualifying points of equal label at the same $g$, the tuples $Z,\bar Z$ differ only in the first entry. Put $D_*=|Z-\bar Z|\le2R_\circ$ and suppose $D_*>0$. Squaring gives
\[
 |\mathcal I(Z)-\mathcal I(\bar Z)|=D_*/(|Z||\bar Z|).
\]
The path in the closure of the image has length at most $K_0$ times this distance. Its norm stays at least $1/(2|Z|)$ since $|\bar Z|\ge C>4K_0 R_\circ$. By the same distance identity inversion on that path is $4|Z|^2$-Lipschitz. As $|Z|/|\bar Z|\le1+2R_\circ/C\le2$, the pulled back path has length at most $8K_0D_*$. It lies in the closure of the auxiliary set by continuity of inversion away from zero.

Parametrize this path by arc length $s$ and write its last two entries as $C_s,M_s$. Each coordinate block changes by at most $16K_0R_\circ$, so $C_s\ge C/2$. Consequently $P_s=M_s/C_s$ is an orthogonal projector by passage to the limit, and
\[
 \|P_s-P\|\le (|M_s-CP|+|C-C_s|\|P\|)/C_s\le C_R/C.
\]
The position $x_s$ is read from the initial component of the first entry and $u_s$ from the second entry. The polynomial formula for $F_u$ shows that the first entry remains $F_{u_s}(x_s)$, even if a multiplier reaches zero. The three bounds hold weakly with $C_s,P_s$ by continuity, for the last bound separately for each $v$. No inverse of a path multiplier is used.

Almost everywhere the derivative of the first entry is
\[
 D_x F_{u_s}(x_s)\dot x_s+
 (0,\dot u_{s,1}J_1(x_s),\ldots,\dot u_{s,m+1}J_{m+1}(x_s)).
\]
Its norm is at most one. Since $|\dot u_s|\le1$, the second term has norm at most $1/C_s\le2/C$, and the first has norm at most $1+2/C$. Applying $I-P_s$ to the first term costs a factor at most $2/C$. Replacing $P_s$ by $P$ adds at most $(C_R/C)(1+2/C)$. Thus the norm of the derivative projected by $I-P$ is at most
\[
 \big((2+C_R)(1+2/C)+2\big)/C .
\]
The arc length parametrization is Lipschitz, so integration over length at most $8K_0D_*$ proves~\eqref{eq:c13}.
\end{proof}

\subsection{A cone for differences}

Fix group dimensions, the multiplicity $j\ge1$ of the largest eigenvalue of $B_0$, and an integer $L\ge2$. Consider models~\eqref{eq:c10} with all $\|B_i\|\le L$, with $B_i\le-I/L$ for $i>0$, and with $B_0$ equal to the identity on a $j$-plane $U\subset E_0$ and at most $(1-1/L)I$ on $D=E_0\ominus U$. The operators are symmetric. These data range over a compact set, by parametrization with orthogonal frames and ordered eigenvalues in closed bounded intervals. Every limiting model occurs for some such choices. Indeed take $L$ large enough to bound all norms, make $1/L$ smaller than the absolute values of the negative eigenvalues for $i>0$ and smaller than the gap below one on $D$ when present. The plane projector depends continuously on these data by~\eqref{eq:c10}, since a matrix of basis columns $A$ for the plane gives the projector $A(A^TA)^{-1}A^T$.

For a tuple $w=(w_0,\ldots,w_{m+1})$ put $p=\pi_U w_0$, $z=\pi_D w_0$ and choose $H=4L$. Use the cone
\begin{equation}\label{eq:c14}
 |z|\le |p|,\qquad |w_i|\le H^i |p|\quad(1\le i\le m).
\end{equation}
There exists $\epsilon>0$ uniform over these models such that for every nonzero $w$ with distance at most $\epsilon |w|$ from the model plane the following hold.
\begin{itemize}
\item The coordinates $(\pi_{E_i}w_i)_{i=0}^m$ cannot all vanish. If all except the $U$ component vanish, \eqref{eq:c14} holds strictly.
\item Inside~\eqref{eq:c14}, $p\ne0$ and
\[
 \langle p,w_1\rangle\ge (1-1/(4L))|p|^2 .
\]
Within the cone, on $|z|=|p|$ one has $\langle z,w_1\rangle\le(1-3/(4L))|p|^2$. Within the cone, on $|w_i|=H^i|p|$ for $1\le i\le m$ one has
\[
 \langle w_i,w_{i+1}\rangle\le -|w_i|^2/(2L).
\]
\end{itemize}

On the plane the projected coordinates are exactly $a_i$. With only the $U$ component nonzero the first two entries coincide and all later ones vanish, giving strict inequalities since $H>1$. In the cone $p=0$ forces $a_0=0$ and all $w_i=0$ for $1\le i\le m$, so all $a_i=0$. Since $B_0$ preserves $U,D$ and $a_0=p+z$, one has
\[
 \langle p,w_1\rangle=|p|^2,\qquad
 \langle z,w_1\rangle=\langle z,B_0 z\rangle\le(1-1/L)|z|^2 .
\]
At the $i$th boundary $|w_i|=H^i|p|$, the component $B_{i-1}a_{i-1}$ has norm at most $H^i |p|/2$. Indeed for $i=1$ the bound is $L\sqrt2 |p|$, and for $i>1$ it is $LH^{i-1}|p|$. By orthogonality $|a_i|^2\ge3|w_i|^2/4$, so
\[
 \langle w_i,w_{i+1}\rangle=\langle a_i,B_i a_i\rangle
 \le -3|w_i|^2/(4L).
\]
All the stated margins therefore hold strictly on the plane for nonzero vectors whenever the corresponding hypotheses hold. If there were no uniform $\epsilon$, one could normalize to unit vectors and pass to a sequence violating one fixed assertion with distances tending to zero. A converging subsequence of models and vectors gives a unit vector on the limit plane. The hypotheses of vanishing projected coordinates, cone membership and boundary equality are closed, and violation gives at least the reverse weak inequality or the prohibited vanishing at the limit. This contradicts the strict margins. Empty groups of constraints are omitted, including all $w_i$ constraints when $m=0$.

\subsection{Choices of scales and labels}

Fix the ordered groups, $j,L$ and the rational $b$ as above. For each such compact family fix a uniform $\epsilon$ and a countable dense list of models, including their subspaces and operators. For each positive integer $R_\circ$ fix the partition and $\delta<\epsilon$ of Lemma~\ref{lem:comparison} before selecting a model from this list. Thus each listed projector has one fixed label function. For the given trajectory take $R_\circ$ larger than its limiting position norm plus two and a listed model whose plane projector $P$ is within $\delta/4$ of the actual limit projector. From now on all subspaces and cone tests refer to this listed model.

By~\eqref{eq:c10}, every tangent vector $\xi$ to the scaled graph at $g=h(t)$ has $|(I-P)\xi|\le(\delta/2)|\xi|$ eventually. For $g_i=r_i h_i(x(t))$ the tuple and tangent vectors are multiplied by a block diagonal map $A_r$ with scalar blocks $\prod_{i<k}r_i^{-1}$ in entry $k$, including one in entry zero. Choose rational $0<\eta<1/2$ so that $|r_i-1|\le\eta$ for all $i$ implies $\|A_r-I\|\le\delta/8$. Then
\[
 |(I-P)A_r\xi|\le(5\delta/8)|\xi|\le\delta |A_r\xi|.
\]
Also $J_k/c_k=o(1)$ for $k\ge1$ by~\eqref{eq:c9} and $c_k\ge(b/t)^k$. The position is unchanged and the other entries tend uniformly to zero. Thus both size tests and the tangent test in~\eqref{eq:c12} hold on the entire ratio range eventually.

After substituting $g_i=r_i h_i(x)$ all label predicates are semialgebraic in $(x,r)$, hence are Boolean combinations of signs of finitely many polynomials in $r$ with polynomial coefficients in $x$. For each polynomial the coefficient vector is eventually zero or eventually nonzero by tameness. In the latter case divide by its positive norm. The resulting vectors converge by tameness to unit vectors, each defining a nonzero polynomial in $r$. The union of their zero sets has empty interior since their product is nonzero. Choose a closed box $\prod_i[l_i,u_i]$ with rational endpoints and positive side lengths inside $\prod_i(1-\eta,1+\eta)$ avoiding this union. Each limit polynomial has constant sign and positive minimum modulus there. Coefficient convergence is uniform convergence of the polynomials on this compact box, so eventually all tests are fixed on the whole box, including the identically zero tests. Hence one common label applies throughout it. Record the box and this label.

Fix rational interior points $\varrho_i$ of the intervals and a rational $\gamma>0$ so small that $\varrho_i\exp([-\gamma,\gamma])\subset[l_i,u_i]$ for all $i$. For a pair of trajectories with the same listed data and label on these boxes, work on any interval where
\begin{equation}\label{eq:c15}
 |\log h_i(x(t))-\log h_i(\bar x(t))|\le\gamma \quad(0\le i\le m).
\end{equation}
Use $g_i(t)=\varrho_i h_i(x(t))$ from the first trajectory. The ratios on the second trajectory are $\varrho_i h_i(x(t))/h_i(\bar x(t))\in[l_i,u_i]$. Thus both points qualify and have equal labels at these common scales. For
\[
 w(t)=\mathcal J_{g(t)}(x(t))-\mathcal J_{g(t)}(\bar x(t))
\]
condition~\eqref{eq:c13} holds. Distinct trajectories give nonzero differences. Since $d_0=1$, $d_{i+1}/d_i=g_i$ and both unscaled entries differentiate to the next entries, the exact equations are
\begin{equation}\label{eq:c16}
 w_i'=g_i w_{i+1}-(d_i'/d_i)w_i,\qquad 0\le i\le m.
\end{equation}
On each single tail we can require $g_0\ge b/(2t)$ and $|d_i'/d_i|\le g_i/(4L)$ for $1\le i\le m$, since $d_i^{\prime}/d_i=\sum_{a=0}^{i-1}h_a^{\prime}/h_a$, each logarithmic derivative is $O(1/t)$ and $t g_i\to\infty$ for $i>0$.

Consequently the cone is forward invariant during~\eqref{eq:c15} for pairs starting strictly inside it. In the cone
\[
 (|p|)'\ge (1-1/(4L))g_0|p|\ge b|p|/(4t).
\]
Indeed $p' = g_0\pi_U w_1$ and the first inner product bound applies by~\eqref{eq:c13}. On $|z|=|p|$ the derivative of $|z|$ is at most $(1-3/(4L))g_0|p|$, strictly below the lower bound for $(|p|)'$. On any boundary $|w_i|=H^i|p|$,
\[
 (|w_i|)'\le(-g_i/(2L)+|d_i'/d_i|)|w_i|\le-g_i|w_i|/(4L)<0
\]
by~\eqref{eq:c16}, whereas $H^i|p|$ increases. All differentiated norms at a contact are positive. At a first contact from the strict interior the derivative of an active left side minus its right side would be nonnegative. This proves invariance.

\subsection{Records and null fibres}

Use as coordinates at an integer time $T$ the map
\begin{equation}\label{eq:c17}
 x\longmapsto (\pi_{E_i}J_i(x))_{i=0}^m.
\end{equation}
Its target $\bigoplus_{i=0}^m E_i$ has dimension $n$. At any point satisfying~\eqref{eq:c12} take one qualifying $g$ and hold it fixed. If a direction $v$ is killed by the differential of~\eqref{eq:c17}, the vector $w=D_x\mathcal J_g(x)v$ satisfies $\pi_{E_i}w_i=0$ for every $0\le i\le m$, since each entry was divided by a fixed positive scalar. By~\eqref{eq:c12} and $\delta<\epsilon$, the first assertion after~\eqref{eq:c14} forces $w=0$, so $v=w_0=0$. Hence~\eqref{eq:c17} is locally invertible. Cover its open regular domain by countably many open sets on each of which it is a diffeomorphism onto an open set.

In one such chart fix all coordinates of~\eqref{eq:c17} except $\pi_U x$, a $j$-dimensional variable. For two distinct points of this fibre at time $T$ satisfying~\eqref{eq:c15} and the common box and label conditions, use the common $g(T)$ above. The scaled difference $w(T)$ then has $\pi_D w_0=0$ and $\pi_{E_i}w_i=0$ for $1\le i\le m$, by equality of the corresponding unscaled coordinates. It is nonzero and satisfies~\eqref{eq:c13}, hence starts strictly inside~\eqref{eq:c14}. Its $p(T)$ is exactly the difference of the free coordinates.

Here are the remaining countable restrictions. Choose a positive integer $A$ so large that
\[
 (m+1)\log 3 < j b A/4 .
\]
Set $\Delta=\gamma/4$. Choose rational numbers $v_i$ so that eventually
\[
 |t h_i'/h_i-v_i|\le \Delta/A .
\]
Indeed choose the $v_i$ within $\Delta/(2A)$ of the finite limits, then take a sufficiently late tail. For the selected scale functions fix a finite $C^2$ cell decomposition as at the start of this appendix. Choose one cell and a positive integer $T$. For a position at time $T$ require existence for all $t\ge T$ and impose the following conditions at every such $t$.
\begin{itemize}
\item The position lies in the chosen cell with $|x|\le R_\circ$, all $h_i>0$ and $t h_0\ge b$.
\item For every ratio in the closed box, \eqref{eq:c12} holds at $g_i=r_i h_i(x)$ with the specified label.
\item With $g_i=\varrho_i h_i(x)$ require $g_0\ge b/(2t)$ and $|\sum_{a=0}^{i-1} h_a'/h_a|\le g_i/(4L)$ for $1\le i\le m$.
\item For all $i$ require $|t h_i'/h_i-v_i|\le\Delta/A$.
\end{itemize}
Finally fix the integers $\lfloor\log h_i(T)/\Delta\rfloor$ for all $i$. Derivatives in these conditions use the cell formula with $V$. Every trajectory in the theorem meets these conditions for some choices, by making $T$ large after the preceding choices. Only the finite index groups, integers, rationals, listed models, finite labels and cells enter the restrictions. The actual limiting frames, operators and logarithmic rates impose no further restrictions.

These sets at time $T$ are Borel. The domain of existence for all future times is a countable intersection of the open domains for positive integer durations. The initial integer conditions are Borel on the positive scales. Each pointwise failure set in $(t,x)$ is semialgebraic, including departure from the cell and the existence of a violating ratio in the box, by quantifier elimination. It is a countable union of closed sets, since polynomial sign conditions are finite unions of intersections of open and closed sets in Euclidean space. For any one closed set, the points whose trajectories hit it in $[T,T+k]$ form a relatively closed set in the domain of all future existence. Indeed for converging initial positions with limit in that domain, pass to a convergent subsequence of hitting times and use joint continuity of $(t,x)\mapsto(t,\Phi_{t-T}(x))$. Union over the closed sets and positive integers $k$ gives all failures.

Fix such a Borel set and a chart and fibre of~\eqref{eq:c17}. For $t_k=T\exp(kA)$, $0\le k\le M_0$, record for every $i$ the integer
\[
 \left\lfloor\frac{\log h_i(t_k)-v_i kA}{\Delta}\right\rfloor.
\]
For $0\le k<M_0$ and $t_k\le t\le t_{k+1}$ integration gives
\[
 |\log h_i(t)-\log h_i(t_k)-v_i\log(t/t_k)|
 \le(\Delta/A)\log(t/t_k)\le\Delta .
\]
Thus the numerator changes by at most $\Delta$ per step, and each floor stays fixed or changes by one in either direction. With the initial integers fixed there are at most $3^{(m+1)M_0}$ records. Equal records give log differences less than $\Delta$ at each sample. Between samples the common linear change cancels and the differences are at most $3\Delta<\gamma$. Hence~\eqref{eq:c15} holds through $t_{M_0}$.

For distinct points of one record, integrating the cone estimate gives
\[
 |p(T)|\le |p(t_{M_0})|\exp\left(-\frac b4\log(t_{M_0}/T)\right)
 \le 2R_\circ\exp(-bM_0A/4).
\]
This bounds the diameter in the free coordinates. Cover each nonempty record in the fibre by a ball of this radius centred at one of its points. The sum of the $j$th powers of the radii is bounded by
\[
 (2R_\circ)^j\exp\big(M_0((m+1)\log 3-jbA/4)\big)\longrightarrow0.
\]
Thus every fibre has zero outer measure. The chart image of the Borel set restricted to the chart is Borel by the continuous inverse. Fubini's theorem in~\eqref{eq:c17} gives nullity there. Local smooth inversion, countable union over charts and data, and pullback by the time-$T$ maps on their open domains as in Section~\ref{sec:flowmeasure} prove Theorem~\ref{thm:poly}. \hfill$\square$

%% file: appD.tex
\section{A nullity criterion and estimates near a bad critical point}\label{app:D}

Throughout this appendix the non-oscillation theorem (Theorem~\ref{thm:NO}) is assumed, and Theorem~\ref{thm:poly} is used as proved in Appendix~\ref{app:C}.

\subsection{A first nullity criterion}\label{sec:firstcrit}

Write the physical polynomial loss, up to a constant, in local Nash coordinates $(\xi,b)$ as $U(\xi,b)$. The centre is $(0,b_*)$. Use the following hypotheses.
\begin{itemize}
\item The potential $U$ is Nash and the metric is Nash and positive definite. The fast block $\xi$ may be empty. Otherwise $U_\xi(0,b)=0$ identically and $U_{\xi\xi}$ is positive definite near the centre.
\item The reduced function $f(b)=U(0,b)$ is Nash and nonconstant on a connected box. Put $g=\nabla f$, $\mathcal H=D^2 f$, $h=|\mathcal H|$. At the centre $g=\mathcal H=0$.
\item Consider nonstationary solutions converging to points in the box with $\xi=0$ and $g=\mathcal H=0$. The flow is the negative Euclidean gradient flow in physical variables.
\end{itemize}

\begin{lemma}\label{lem:criterion}
In a sufficiently small box there are Nash coordinates $(v,s)$ agreeing with $(0,b)$ on the zero section such that, outside a null set of starts, every such solution satisfies on a tail
\[
 |v|\le C_0 |g(s)|,\quad 0<|g(s)|=o(h(s)),\quad
 |(\log |g(s)|)'|\le C h(s),\quad \liminf_{t\to\infty}t h(s(t))>0,
\]
and
\begin{equation}\label{eq:psd-limit}
 \lim_{t\to\infty}\frac{\mathcal H(s(t))}{h(s(t))}\ \text{is positive semidefinite}.
\end{equation}
This limit has Frobenius norm one. If $q$ is the physical limit and $a=|\nabla L(W)|$, then $a\asymp |g(s)|$, $a=o(|W-q|)$ and the physical point represented by $(0,s)$ is within $O(a)$ of $W$.
\end{lemma}

\subsubsection*{Gradient estimate and equations}

\begin{proof}[Proof of Lemma~\ref{lem:criterion}]
All boxes below have closure in larger coordinate neighbourhoods.

Decompose the set $h=0$ in a box into finitely many cells, each connected by piecewise $C^1$ paths. On each, $Dg=0$ gives constant $g$. Shrinking excludes the cells whose closures miss the centre, so $g=0$ on $h=0$. At each such zero $s_*$ one has $|g|=o(h)$ as $s\to s_*$ with $h>0$. Otherwise selection from the offending set at distance $t$ from $s_*$ gives (since the set of distances contains an interval at zero) an arc $\gamma$ from $s_*$ with $|g|\ge\epsilon h>0$, smooth away from its initial point. On a short interval $h\circ\gamma$ is increasing and each coordinate is monotone by one-variable semialgebraic monotonicity. Hence
\[
 |g(\gamma(t))|\le h(\gamma(t))\operatorname{length}(\gamma|_{[0,t]}),
\]
by integrating $Dg$. The length tends to zero since it is bounded by the sum of the coordinate variations. This is a contradiction. Shrink so $|g|\le h$. Also $\{g=0\}$ is null. It is semialgebraic and has empty interior by analyticity and nonconstancy, hence has lower dimension by cell decomposition.

Let $G$ denote the inverse metric in $(\xi,b)$. Define
\[
 \mathsf J_0=G_{\xi\xi}(0,b_*)^{1/2},\qquad
 \mathsf D_0(b)=G_{b\xi}(0,b)G_{\xi\xi}(0,b)^{-1},\qquad
 v=\mathsf J_0^{-1}\xi,\qquad s=b-\mathsf D_0(b)\xi .
\]
The differential on the section has rows $(\mathsf J_0^{-1},0)$ and $(-\mathsf D_0,I)$, so this is a local Nash diffeomorphism. The new inverse metric is the congruence by this differential. Its mixed block is zero on the section by $G_{b\xi}-\mathsf D_0G_{\xi\xi}=0$, and its fast block is the identity at the centre. If the fast block is empty use $s=b$ and omit all fast blocks. At the centre the gradient vanishes and the transformed Hessian has only the fast block $A_0=\mathsf J_0^TU_{\xi\xi}\mathsf J_0>0$, since $U_{\xi b}=0$ on the section and $\mathcal H=0$ at the centre.

Write the new velocity as $\mathcal V=(P_f,Y_f)$. Its differential at the centre is $A_*=\operatorname{diag}(-A_0,0)$. Choose $\kappa>0$ with $A_0\ge2\kappa I$, or $\kappa=1$ for an empty fast block. On a smaller convex box $\operatorname{sym}(P_f)_v\le-\kappa I$ by continuity. The velocity on $v=0$ is $O(|g|)$ by the coordinate transformation and the vanishing fast partial.

For a fixed $C\ge1$ it follows by integration along fast segments and the chain rule that
\[
 (|v|)'\le-\kappa |v|+C|g|\quad(v\ne0),\qquad
 |\mathcal V|\le C(|v|+|g|),\qquad
 |\dot g|\le C h(|v|+|g|).
\]
Choose $C_0>2C/\kappa$ and shrink until $C_0C(1+C_0)h<\kappa C_0-C$. At equality $|v|=C_0|g|$ on a nonstationary solution both norms are positive by uniqueness. The derivative of $|v|-C_0|g|$ is at most
\[
 (-\kappa C_0+C+C_0C(1+C_0)h)|g|<0.
\]
Thus the cone $|v|\le C_0|g|$ is invariant while the solution stays in the box. Inside it, $g\ne0$, $h>0$ and the logarithmic derivative bound follows by division. With no fast coordinates every nonstationary tail is inside.

Inside the cone the physical speed is $O(|g|)$ by bounded coordinate derivatives. Conversely $U_b(\xi,b)=g(b)+O(|\xi|^2)$ since $U_{b\xi}(0,b)=0$. As $b-s=O(|v|)$ and $Dg$ vanishes at the limit, $g(b)-g(s)=o(|v|)$ in the sense of a bound by a factor tending to zero times $|v|$. Thus $|U_b|\ge |g(s)|/2$ eventually and $a\asymp |g(s)|$. Also $g(s)=o(|W-q|)$ by differentiability at the limit and local Lipschitz continuity of the chart. The distance to the point $(0,s)$ in physical space is $O(|v|)=O(a)$.

\subsubsection*{Tails outside the cone}

If the solution never enters the cone on a tail, then $|v|$ decays at rate at least $\kappa/2$ and $|\mathcal V|\le C(1+1/C_0)|v|$. For $x=(v,s)$ write $\mathcal V(x)=A_*x+E_*(x)$. Bound $\|D^2E_*\|\le C_2$ on a larger box and shrink the working box $\mathcal B$ so
\[
 \varepsilon=\sup_{\mathcal B}\|DE_*\|+C_2\operatorname{diam}\mathcal B<\kappa/12
\]
using $DE_*=0$ at the centre. For solutions with limit in this box reset time to zero at an integer after which they stay in the box and outside the cone. Two such tails have $a_i(t)=x_i(t)-x_i^\infty$ bounded by $C_1e^{-\kappa t/2}$ uniformly, by integrating the speed. Set $d(t)=a_1(t)-a_2(t)$, $q_0=x_1^\infty-x_2^\infty$. Subtracting the stationary equations at the limits from the evolution equations and taking the difference gives
\[
 \dot d=A_*d+E_*(x_1)-E_*(x_2)-E_*(x_1^\infty)+E_*(x_2^\infty).
\]
The two segments used to integrate the differences of $E_*$ have vectors $q_0+d$ and $q_0$, and corresponding points differ by $a_2+\theta d$ for $0\le\theta\le1$. Hence the forcing is bounded by $\varepsilon |d|+C_2 C_1e^{-\kappa t/2}|q_0|$. Put $D_{\rm sup}=\sup_{t\ge0}e^{\kappa t/4}|d(t)|<\infty$. Integrate the fast part forward with kernel bounded by $e^{-\kappa(t-s)}$ and the slow part backwards from zero at infinity. After weighting, the kernel integrals are bounded by $\int_0^t e^{-3\kappa(t-u)/4}\,du\le4/(3\kappa)$ and $\int_t^\infty e^{-\kappa(u-t)/4}\,du=4/\kappa$, respectively. Thus
\[
 D_{\rm sup}\le |d_v(0)|+(6/\kappa)(\varepsilon D_{\rm sup}+C_2C_1|q_0|).
\]
Absorption gives $|x_1(0)-x_2(0)|\le |q_0|+D_{\rm sup}\le C(|d_v(0)|+|q_0|)$. Since $(q_0)_v=0$, the initial point is a single-valued Lipschitz function of $(v(0),s^\infty)$ on the realized parameter set. This set lies in the product of the fast space and $\{g=0\}$, which is null. A Lipschitz map in equal dimensions takes null sets to null sets by ball coverings, even on a subset. This proves nullity after taking integer-time preimages.

\subsubsection*{The limiting reduced Hessian}

On an inside tail $h>0$ tends to zero and $(1/h)'$ has an extended limit by tameness, since $h$ is Nash where positive. Integrating from a fixed late time and dividing by $t$ shows that $1/(th)$ has the same limit, also for an infinite limit by one-sided bounds. If it were $+\infty$, then $h=o(1/t)$ and the logarithmic derivative bound would give $|g|\ge c t^{-1/2}$ eventually, by integration of $(\log|g|)'\ge-1/(2t)$. This contradicts $|g|=o(h)$. Thus $\liminf th>0$.

By tameness $\mathcal H/h$ has a limit of norm one. Write $\zeta(s)$ for the physical parametrization of the section $(0,s)$. At the limit $q$ the physical Hessian is positive semidefinite with kernel of dimension $\dim b>0$ by congruence, since the fast block is positive definite, the mixed block vanishes in $(\xi,b)$ and $\mathcal H=0$. Hence $\lambda=\lambda_{\max}(-D^2 L(W))\to0$. If~\eqref{eq:psd-limit} fails, there is a fixed unit vector $w$ with $\mathcal H[w,w]\le-c h$ eventually. But
\[
 \mathcal H[w,w]=D^2L(W)[D\zeta\,w,D\zeta\,w]+O(a).
\]
Indeed $f=L\circ\zeta$ up to a constant, $|\zeta(s)-W|=O(a)$, the physical Hessian is locally Lipschitz, $|\nabla L(\zeta(s))|=O(a)$ and the first two derivatives of $\zeta$ are bounded. Since $a=o(h)$, the Rayleigh quotient gives $\lambda\ge c' h$ eventually. Thus $\liminf t\lambda>0$. By Theorem~\ref{thm:poly}, proved independently in Appendix~\ref{app:C}, these starts form a null set. This proves Lemma~\ref{lem:criterion}.
\end{proof}

\subsection{Elimination of the positive middle block}\label{sec:elim}

Consider a chart at a bad positive semidefinite point, as in Appendix~\ref{app:B}. In the Euclidean direct sum of the middle slots take $y$ along the orthogonal complement of the kernel of
\[
 (\delta X_i)_{2\le i<N}\longmapsto H\sum_i K_i[\delta X_i]P
\]
at the centre, using translated orthonormal coordinates. Let $b$ consist of the remaining middle coordinates, both endpoints and $z$. By Lemma~\ref{lem:psd} the $yy$ block of $D^2 f_0$ is positive definite, and the $bb$ and mixed blocks are zero at the centre. If the complement is empty omit $y$ and all terms involving it. Otherwise the implicit function theorem gives a unique nearby solution $y=y_*(b)$ of $(f_0)_y=0$. Its graph in a small product box is defined by this polynomial equation and the box inequalities. Thus $y_*$ is Nash. Write the blocks of the raw Hessian of $f_0$ in $(b,y)$ on this graph as
\[
 \begin{pmatrix}B_0&C_0\\C_0^T&A_0\end{pmatrix},\qquad A_0\ge cI .
\]
Here and below the raw Hessian includes passive zero rows when needed. For $f(b)=f_0(b,y_*(b))$ differentiation gives
\[
 Dy_*=-A_0^{-1}C_0^T,\quad g=(f_0)_b,\qquad
 \mathcal H=B_0-C_0 A_0^{-1}C_0^T.
\]
In particular for variations $(w,l)$ the raw quadratic form is
\[
 \mathcal H[w,w]+\langle A_0(l-Dy_*w),l-Dy_*w\rangle .
\]
At the centre $Dy_*=0$ and $\mathcal H=0$.

Use fast variables $\xi=(u,y-y_*(b))$. On $\xi=0$ the two fast partials vanish, by Appendix~\ref{app:B} and the graph equation. The fast Hessian there has positive definite diagonal blocks $L_{uu},A_0$ and zero cross block, hence remains positive definite nearby. The reduced function is exactly $f$ after subtracting the central value. The coordinate map and its inverse are Nash and the physical metric pulls back as in Section~\ref{sec:active}. Every nearby critical point lies on this section. Its full Hessian rank equals $\dim\xi+\operatorname{rank}\mathcal H$, since mixed fast and slow derivatives vanish there. Accordingly every such point of the central full Hessian rank has $g=\mathcal H=0$.

The reduced function cannot be constant on the box. Otherwise the entire section would consist of critical points with positive semidefinite Hessian. If $y$ is absent, Lemma~\ref{lem:psd} would give $K=0$ on an open set, impossible since the middle product can map a first coordinate to a first coordinate. If $y$ is present, some $K_i$ is nonzero as a linear map at the centre. Then both $L_i,R_i$ stay nonzero nearby. By Lemma~\ref{lem:psd}, $L_i B R_i A=0$ for every $B$ on the section, hence $R_i A=0$. Differentiation at the centre in an arbitrary $A$ direction gives $R_i\delta A=0$, since the middle variables have zero derivative in this direction by $Dy_*=0$. This forces $R_i=0$ there because $m>0$, a contradiction.

For each possible full Hessian rank take a countable subcover of the bad positive semidefinite points of that rank by the boxes of Lemma~\ref{lem:criterion} centred at points of that rank. For a solution with such limit $q$, use a box from its rank cover containing $q$. The preceding rank identity verifies the limit hypothesis even when $q$ differs from the centre. Thus outside a null set only tails satisfying Lemma~\ref{lem:criterion}, including~\eqref{eq:psd-limit}, need be considered. In particular the physical Hessian at $q$ has a kernel, since the nonconstant reduced function has at least one variable.

\subsection{Energy, distance and time}\label{sec:energy}

Put $s_0=|W(t)-q|$, $a=|\nabla L(W(t))|$ and $e=L(W(t))-L(q)$. They are positive on a nonstationary tail by uniqueness and strict descent. Then for some $p>2$,
\begin{equation}\label{eq:scales}
 e\asymp s_0 a,\qquad e\asymp s_0^p,\qquad t\asymp s_0^{2-p}.
\end{equation}
Indeed the unit velocity is semialgebraic as a function of $W$ away from critical points, so it tends to a unit vector $u_\infty$ by tameness. Write $\ell(t)=\int_t^\infty a(\tau)\,d\tau$. Integrating the velocity gives $(q-W(t))/\ell(t)\to u_\infty$, since the norm of the error is bounded by the supremum of the unit velocity error after $t$. Thus $s_0\sim\ell(t)$ and $s_0'=\langle (W-q)/s_0,\dot W\rangle\sim-a$. Here $\sim$ denotes a ratio tending to one.

The ratio $s_0a/e$ has an extended limit by tameness. On the eventual interval where $s_0$ decreases, regard $e$ as a function of $s_0$. Then
\[
 \frac{de}{ds_0}=\frac{a^2}{-s_0'}\ge a,\qquad
 \frac{d\log e}{d\log s_0}\sim\frac{s_0 a}{e}.
\]
By the level estimate~\eqref{eq:lojasiewicz}, $a\ge c e^\theta$ on the tail for some $\theta<1$. Integrating the derivative of $e^{1-\theta}$ from zero gives $e^{1-\theta}\ge c(1-\theta)s_0$. An infinite logarithmic derivative limit would give $e\le C_k s_0^k$ for every $k>0$ by integration up to a fixed small radius, contradicting this lower bound. A zero limit would give $e\ge c' s_0$ by using the upper bound one on the derivative, contrary to $e=O(s_0^2)$ by Taylor expansion at $q$. This proves the first comparison.

For the second comparison take $C$ large enough that the tail belongs in polar coordinates to the semialgebraic set
\[
 0<r<r_*,\quad |u|=1,\quad E(r,u)=L(q+ru)-L(q)>0,\quad
 r|\nabla L(q+ru)|\le C E(r,u).
\]
Take a finite cylindrical cell decomposition with $r$ first and the other coordinates in a bounded cube. For each cell the fibres over $r$ admit paths within the fibre of uniformly bounded length joining any two points. To see this, construct a semialgebraic family of paths with parameters $r$ and the endpoints by induction on the number of fibre coordinates. Start with a point in zero dimensions. For a graph lift the path in the base by its continuous defining function. For an interval lift it by the midpoint of the two continuous bounds, adding vertical segments at both ends. The bounds are finite by the cube restriction. Parametrize the pieces on fixed subdivisions of $[0,1]$. Each coordinate is bounded and has a uniformly bounded number of monotonicity intervals by semialgebraic cell decomposition in the parameters and path variable, splitting at derivative sign changes and nonsmooth points. Its total variation is uniformly bounded, hence so is the length.

Along such a path the absolute change of $\log E$ is bounded by $C$ times its length, by the gradient condition and piecewise differentiation. By tameness applied to $(s_0,(W-q)/s_0)$ the tail eventually occupies one cell. Its base contains an interval $(0,r_1)$ since $s_0$ decreases continuously to zero. Choose a semialgebraic section there by the same graph and midpoint construction. Write $E_1(r)$ for its energy, which is positive and tends to zero by continuity of $L$.

By Lemma~\ref{lem:power}, $E_1(r)\asymp r^p$ for some rational $p$. The bounded logarithmic variation gives $e\asymp s_0^p$ on the tail. Since $a=o(s_0)$ by Lemma~\ref{lem:criterion}, $e=o(s_0^2)$, so $p>2$. Finally $-s_0'\asymp s_0^{p-1}$ gives upper and positive lower bounds on $(s_0^{2-p})'$, proving the last comparison.

\subsection{Values on the section}\label{sec:section}

In all residual expressions evaluate the variables at $b=s$, $y=y_*(s)$, $u=0$, where $s$ is the corrected coordinate of Lemma~\ref{lem:criterion}. Denote the physical point there by $\widetilde W$. Then $|\widetilde W-W|=O(a)$ and $|\widetilde W-q|=O(s_0)$. Taylor expansion with bounded Hessian and the chain rule give
\[
 f_0=e+O(a^2),\qquad |\nabla f_0|=O(a).
\]
The gradient here is in all residual layers, since the raw section with $u=0$ realizes $f_0$ in those variables before elimination and the eliminated partials vanish.

Since $a^2=o(s_0a)$,~\eqref{eq:scales} gives $f_0\sim e$. Write
\[
 \nu=\max(0,\lambda_{\max}(-D^2 f_0)),\qquad
 \lambda=\lambda_{\max}(-D^2 L(W(t))).
\]
Then
\begin{equation}\label{eq:nu}
 \nu=o(h),\qquad \nu\le C(\max(0,\lambda)+a).
\end{equation}
Indeed~\eqref{eq:psd-limit} gives $\mathcal H[w,w]\ge-o(h)|w|^2$ uniformly, and the completed square above gives the same lower bound for the raw form on unit vectors. For the other estimate, the physical Hessian at $\widetilde W$ differs from that at $W$ by $O(a)$ by bounded third derivatives. For the raw parametrization $\chi$ with $u=0$ and a unit residual vector $w$, the Hessian is
\[
 D^2L(\widetilde W)[D\chi\,w,D\chi\,w]
 +\langle\nabla L(\widetilde W),D^2\chi[w,w]\rangle .
\]
The derivatives of $\chi$ are bounded, and $|\nabla L(\widetilde W)|=O(a)$, giving~\eqref{eq:nu}. Also $\lambda\to0$ since $D^2L(q)$ is positive semidefinite with kernel.

\subsection{Mixed derivatives}\label{sec:mixed}

We claim
\begin{equation}\label{eq:K}
 |K|\le C\nu.
\end{equation}

For variations $\alpha,\beta$ of the raw residual layers one has
\[
 D^2 f_0[\alpha,\beta]
 =\langle d\Psi[\alpha],d\Psi[\beta]\rangle
 +\langle\Psi-T,d^2\Psi[\alpha,\beta]\rangle .
\]
If $K=0$ the bound already holds. Otherwise take a maximal singular pair $K v=\|K\|u$ with unit vectors and put $j=e_1u^T$, $a_1=v e_1^T$ in the $J,A$ slots respectively, with $e_1$ the first omitted coordinate. Then $\langle D,jK a_1\rangle=t_1\|K\|$. On their sum the first product variation is $O(|K|)$ and the second is twice $jK a_1$ embedded in the leading rectangle. Since $\Psi=O(|K|)$ the Hessian value is $-2t_1\|K\|+O(|K|^2)$. It is at least $-2\nu$. Since $|K|\le\sqrt{\min(b_1,b_{N-1})}\|K\|$ and $K\to0$, absorption proves~\eqref{eq:K}.

For each unit variation $B$ in middle slot $i$,
\begin{equation}\label{eq:mixed}
 |K_i[B]A|+|JK_i[B]|
 \le C\sqrt{\nu}\big(\sqrt{\nu}+|K_i[B]|\big).
\end{equation}
To prove this, the positive semidefinite form $D^2f_0+\nu\,\mathrm{Id}$ has pure value at most $C|K|^2+\nu=O(\nu)$ on either unit endpoint variation. On $B$ its value is $|X_N K_i[B]X_1|^2+\nu\le C|K_i[B]|^2+\nu$. Cauchy-Schwarz for this form bounds either mixed pairing by the right side of~\eqref{eq:mixed}. The identity contributes zero to this pairing. The first product variations have norms $O(|K|)$ and $O(|K_i[B]|)$ respectively, and the mixed second variation has norm $O(|K_i[B]|)$. Thus the squared product part is $O(|K|\,|K_i[B]|)$, which is absorbed using~\eqref{eq:K} and $\nu\to0$. The remaining pairings are $-\langle D,jK_i[B]A\rangle$ and $-\langle D,JK_i[B]a_1\rangle$. Taking the supremum over unit $j$ and $a_1$ respectively and multiplying by the fixed inverse of $D$ proves~\eqref{eq:mixed}, including $\nu=0$.

\subsection{Size of the reduced Hessian}\label{sec:hsize}

We have
\begin{equation}\label{eq:hsize}
 h=O(s_0^2),\qquad \nu=o(s_0^2).
\end{equation}
At $q$ the lift $w\mapsto (w,Dy_*(s^\infty)w)$ maps the slow space isomorphically to the kernel of the raw Hessian by the square completion and $\mathcal H(s^\infty)=0$. Here $s^\infty$ is the slow coordinate of $q$. By Lemma~\ref{lem:psd} this kernel is the direct sum of the passive space, the two endpoint spaces and the middle kernel
\[
 \mathcal K=\ker\big(B\mapsto H\,dK[B]\,P\big)\big|_q .
\]
Let $l_i=|L_i||R_i|$. Each slot with $l_i(q)=0$ is entirely in $\mathcal K$. Split off each such slot separately, and take as one further summand the kernel restricted to all remaining slots. This is a direct sum since the slots split off contribute zero to the defining map.

Consider the section parametrization $b\mapsto\Psi(b,y_*(b))$. Its differential at $s^\infty$ is zero, since every lift there is in the raw kernel and the raw Hessian there is exactly the Gram form of $d\Psi$. The section value at $s^\infty$ is zero as well. Taylor expansion and $|s-s^\infty|=O(s_0)$ therefore give $|\Psi|=O(s_0^2)$.

Take a fixed basis in each summand. We bound the raw quadratic value at the current section point on each fixed basis vector. All variables there differ from their limiting values by $O(s_0)$ by smoothness. The passive values vanish and each pure endpoint value is $O(|K|^2)=O(s_0^2)$ since $K(q)=0$. For middle kernel vectors $B$, $d\Psi[B]$ vanishes at $q$ by Lemma~\ref{lem:psd} and its proof, so the Gram value is $O(s_0^2)$. The other part is $\langle\Psi-T,d^2\Psi[B,B]\rangle$. For a single slot this is zero. On the remaining summand the term with $\Psi$ is $O(s_0^2)$ by the section estimate and boundedness of $d^2\Psi$. For the target part a pair $i<j$ in this summand contributes, up to a constant factor,
\[
 -\operatorname{tr}\big(D J L_j B_j (X_{j-1}\cdots X_{i+1}) B_i R_i A\big).
\]
At $q$ both $R_i A=0$ and $J L_j=0$, since $L_i,R_j$ are nonzero and Lemma~\ref{lem:psd} holds for arbitrary slot variations. Each vanishing factor is $O(s_0)$, giving $O(s_0^2)$ for the trace.

For a fixed lifted basis vector $k=(w,Dy_*(s^\infty)w)$ the current lift differs by $\Delta k=O(s_0)$. Writing $B_{\rm raw}$ for the current Hessian, $B_{\rm raw}k=O(s_0)$ since the limiting Hessian kills $k$. The change of quadratic value is
\[
 2\langle B_{\rm raw}k,\Delta k\rangle+\langle B_{\rm raw}\Delta k,\Delta k\rangle=O(s_0^2).
\]
The value on the current lift equals $\mathcal H[w,w]$. Thus on a fixed basis of slow vectors all quadratic values are $O(s_0^2)$. If $h/s_0^2$ were unbounded, take a subsequence on which it tends to infinity. The positive semidefinite limit in~\eqref{eq:psd-limit} would have zero value on every basis vector and hence annihilate each of them. This contradicts norm one. The second assertion of~\eqref{eq:hsize} now follows from~\eqref{eq:nu}.

\subsection{Consequences of a small expansion rate}\label{sec:smallexp}

If $\liminf t\lambda\le0$, choose times tending to infinity with $t\max(0,\lambda)\to0$. By~\eqref{eq:scales}, $1/t\asymp e/s_0^2$ and $a\asymp e/s_0=o(e/s_0^2)$. Thus~\eqref{eq:nu} and~\eqref{eq:hsize} give, along this sequence,
\begin{equation}\label{eq:seq7}
 \nu=o(e/s_0^2),\qquad \nu^2=o(e),
\end{equation}
where the second estimate follows by multiplying the first by $\nu=o(s_0^2)$. Boundedness of the endpoints,~\eqref{eq:K} and $f_0\sim e$ now give
\begin{equation}\label{eq:seq8}
 |\Psi|^2=O(|K|^2)=o(e),\qquad -\operatorname{tr}(ADJK)\sim e.
\end{equation}

%% file: appE.tex
\section{Proof of Theorem~\ref{thm:global} and Corollary~\ref{cor:conj}}\label{app:E}

Return to the network notation of Appendices~\ref{app:A} to~\ref{app:D}. The non-oscillation theorem (Theorem~\ref{thm:NO}) is assumed for $N\ge3$. By Proposition~\ref{prop:basic} and Section~\ref{sec:flowmeasure} it suffices to treat nonstationary trajectories with bad positive semidefinite limit $q$ at depth $N\ge3$. Exclude the null sets in the countable rank covers of Section~\ref{sec:elim}. We prove $\liminf t\lambda>0$ for every remaining such trajectory. Suppose otherwise and use the sequence of~\eqref{eq:seq7} and~\eqref{eq:seq8} throughout this appendix.

All residual matrices, their variations and the derivatives of $f_0,K,\Psi$ without argument are evaluated at the section point $\widetilde W$ of Section~\ref{sec:section}, with $u=0$, $b=s$, $y=y_*(s)$. The variations are in the independent residual layers before elimination. A value at $q$ uses the limit in the same chart. Each current layer differs from its value there by $O(s_0)$. The quantities $s_0,e,a,\lambda$ still refer to $W(t)$.

\subsection{Vanishing of the middle differential}\label{sec:dK}

\begin{lemma}\label{lem:dK}
Along the sequence, $dK(q)=0$.
\end{lemma}

\begin{proof}
If $dK(q)\ne0$, one slot $i$ has $L_i(q),R_i(q)$ both nonzero, so $\|L_i\|,\|R_i\|$ are bounded below by positive constants. Choose a full orthonormal basis of right singular vectors of $R_i$. For a positive singular value $\sigma$ with pair $R_i v=\sigma u$, take $B=w u^T$ where $w$ is a maximal unit right singular vector of $L_i$. Then $|B|=1$ and
\[
 K_i[B]=\sigma (L_i w)v^T,\qquad
 |K_i[B]A|=\sigma\|L_i\|\,|v^T A|.
\]
By~\eqref{eq:mixed}, dividing by $\|L_i\|$ gives $\sigma|v^T A|\le C(\nu+\sqrt\nu\,\sigma)$, also true for $\sigma=0$. Let $A'$ be the orthogonal projection of $A$ onto the span of those basis vectors $v$ with $|v^T A|>2C\sqrt\nu$. On each retained direction the term $C\sqrt\nu\,\sigma$ is at most half the left side, so $\sigma|v^T A|\le2C\nu$. On each discarded direction $|v^T A|\le2C\sqrt\nu$. Summing squares gives
\[
 |A-A'|=O(\sqrt\nu),\qquad |R_i A'|=O(\nu).
\]
For each positive singular pair $L_i v=\sigma u$ use instead $B=v w^T$ with $w$ a maximal unit left singular vector of $R_i$. Then $K_i[B]=\sigma u w^T R_i$, so $\sigma|Ju|\le C(\nu+\sqrt\nu\,\sigma)$ by the other term of~\eqref{eq:mixed}. Complete the left vectors by zero directions and project $J$ on the right onto the span of those with $|Ju|>2C\sqrt\nu$. This gives
\[
 |J-J'|=O(\sqrt\nu),\qquad |J'L_i|=O(\nu).
\]
No continuity of these singular vectors is needed.

Write $\tau(A,J)=\operatorname{tr}(ADJK)$ with $K$ fixed at the current point. Each endpoint partial of $\tfrac12|\Psi|^2$ is $O(|K|^2)$ because $\Psi$ and its endpoint differentials are $O(|K|)$. Hence the two partial gradients of $\tau$ at $(A,J)$ have size $O(a+|K|^2)$ by Section~\ref{sec:section}. Put $\Delta A=A'-A$, $\Delta J=J'-J$. In
\[
 \tau(A',J')-\tau(A,J)=
 \tau(\Delta A,J)+\tau(A,\Delta J)+\tau(\Delta A,\Delta J)
\]
the first two terms are $O((a+|K|^2)\sqrt\nu)=o(e)$ by $\sqrt\nu=o(s_0)$ and~\eqref{eq:scales},~\eqref{eq:seq8}. The last is $O(\nu|K|)=o(e)$ by~\eqref{eq:K},~\eqref{eq:seq7}. But
\[
 \tau(A',J')=\operatorname{tr}(D(J'L_i)X_i(R_i A'))=O(\nu^2)=o(e),
\]
contradicting~\eqref{eq:seq8}. This proves $dK(q)=0$.
\end{proof}

\subsection{Two disjoint variations}\label{sec:twovar}

Write $n_*=N-2$, $B_i=X_{i+1}:E_{i-1}\to E_i$ for $1\le i\le n_*$, where $E_i=\mathbb R^{b_{i+1}}$ for $0\le i\le n_*$. Set
\[
 \mathsf T_i=B_i\cdots B_1,\qquad \mathsf S_i=B_{n_*}\cdots B_{i+1},\qquad
 \mathsf T_0=I,\quad \mathsf S_{n_*}=I,\quad K=\mathsf S_i \mathsf T_i .
\]
Let $k$ be the first index with $\mathsf T_k(q)=0$ and $l$ the last with $\mathsf S_{l-1}(q)=0$. Both exist by $K(q)=0$. If $k\ge l$, then $\mathsf T_{k-1}(q)\ne0$ by minimality of $k$, and $\mathsf S_k(q)\ne0$ by maximality of $l$ or $\mathsf S_{n_*}=I$. Some linear map in slot $k$ takes a nonzero vector of the former image outside the kernel of the latter, contradicting $dK(q)=0$. Hence $k<l$. This already excludes $n_*=1$.

Set $U_i=\operatorname{im}\mathsf T_i(q)$. Choose complements $Z_i$ of $U_i$ in $E_i$ backwards, starting with $Z_{n_*}=E_{n_*}$, so that $B_i(q)Z_{i-1}\subset Z_i$. Indeed for any $v\in E_{i-1}$ the $U_i$ component of $B_i(q)v$ along $Z_i$ equals $B_i(q)u$ for some $u\in U_{i-1}$ because $B_i(q)U_{i-1}=U_i$. Thus $v-u$ lies in the inverse image of $Z_i$. This inverse image maps onto $E_{i-1}/U_{i-1}$, so lifts there of a quotient basis span a suitable $Z_{i-1}$.

Fix $\mathsf F_i\subset E_0$ complementary to $\ker \mathsf T_i(q)$. The maps
\[
 M_i:\mathsf F_i\oplus Z_i\longrightarrow E_i,\qquad
 M_i(f,z)=\mathsf T_i f+z
\]
are isomorphisms at the limit since $\mathsf T_i(q)|_{\mathsf F_i}$ maps bijectively onto $U_i$. They remain invertible nearby. Let $\Gamma_i:E_i\to E_0$ be the first component of $M_i^{-1}$ followed by inclusion, and put $\mathsf P_i=\mathsf T_i\Gamma_i$. Thus $\mathsf P_i$ projects onto $\mathsf T_i \mathsf F_i$ along $Z_i$, even if the rank of $\mathsf T_i$ changes. Both maps depend smoothly on the layers and are locally bounded. We have $\mathsf P_0=I$ and $\mathsf P_i=0$ for $i\ge k$ since then $\mathsf F_i=0$. At the limit
\[
 \mathsf P_i(q)B_i(q)=B_i(q)\mathsf P_{i-1}(q)
\]
by the two inclusions for $U_{i-1},Z_{i-1}$.

Define a variation $\eta$ by $\eta_i=B_i\mathsf P_{i-1}-\mathsf P_iB_i$. It vanishes at the limit, so $|\eta|=O(s_0)$ by smoothness. It is supported in slots $1,\ldots,k$. In every differential the variation is held fixed at its current value. For each prefix, the product rule and cancellation give
\[
 d\mathsf T_i[\eta]=\sum_{j=1}^i B_i\cdots B_{j+1}(B_j\mathsf P_{j-1}-\mathsf P_jB_j)\mathsf T_{j-1}
 =\mathsf T_i \mathsf P_0-\mathsf P_i\mathsf T_i.
\]
In particular $d\mathsf T_k[\eta]=\mathsf T_k$ and $dK[\eta]=K$. For the component $\eta^{[i]}$ supported just in slot $i$,
\[
 \begin{aligned}
 dK[\eta^{[i]}]&=\mathsf S_i\eta_i\mathsf T_{i-1}\\
 &=\mathsf S_{i-1}\mathsf P_{i-1}\mathsf T_{i-1}-\mathsf S_i\mathsf P_i\mathsf T_i\\
 &=K(\Gamma_{i-1}\mathsf T_{i-1}-\Gamma_i \mathsf T_i).
 \end{aligned}
\]
This has norm $O(|K|)$ for each slot separately.

Apply the same construction to $\widehat B_j=B_{n_*+1-j}^T$ in the reversed spaces. Its product is $K^T$ and its prefix of length $j$ is $\mathsf S_{n_*-j}^T$, first zero at the limit for $j=n_*-l+1$. Transposing the resulting variation back in reverse order gives $\delta$ supported in slots $l,\ldots,n_*$, with
\[
 |\delta|=O(s_0),\qquad d\mathsf S_{l-1}[\delta]=\mathsf S_{l-1},\qquad
 dK[\delta]=K,\qquad |dK[\delta^{[i]}]|=O(|K|).
\]
Indeed each of these differentials transposes to the corresponding prefix, product or single-slot differential of the reversed chain. In $K=\mathsf S_{l-1}(B_{l-1}\cdots B_{k+1})\mathsf T_k$, $\eta$ varies only $\mathsf T_k$, $\delta$ varies only $\mathsf S_{l-1}$, and the intervening product is the identity when $l=k+1$. Therefore
\[
 d^2K[\eta,\delta]=d\mathsf S_{l-1}[\delta](B_{l-1}\cdots B_{k+1})d\mathsf T_k[\eta]=K .
\]

\subsection{Contradiction and proof of Theorem~\ref{thm:global}}\label{sec:contradiction}

Use the positive semidefinite form $\mathcal Q=D^2 f_0+\nu\,\mathrm{Id}$ at the same section point. For any one component $\alpha=\eta^{[i]}$ or $\delta^{[i]}$, affinity in that slot gives
\[
 \mathcal Q[\alpha,\alpha]=|X_N dK[\alpha]X_1|^2+\nu|\alpha|^2
 =O(|K|^2+\nu s_0^2)=o(e)
\]
by~\eqref{eq:seq7},~\eqref{eq:seq8} and the individual bounds. By Cauchy-Schwarz for $\mathcal Q$ each pairing of two such components is $o(e)$. Finite summation gives $\mathcal Q[\eta,\delta]=o(e)$. The supports are disjoint, so the identity term in this pairing is zero. Since $d\Psi[\eta]=d\Psi[\delta]=d^2\Psi[\eta,\delta]=\Psi$, the raw Hessian formula gives
\[
 \mathcal Q[\eta,\delta]=|\Psi|^2+\langle\Psi-T,\Psi\rangle
 =f_0+\tfrac32|\Psi|^2\sim e
\]
by Section~\ref{sec:section} and~\eqref{eq:seq8}. This contradiction proves $\liminf t\lambda>0$. Also $\lambda\to0$ by Section~\ref{sec:section}. Theorem~\ref{thm:poly} for the polynomial gradient $V=-\nabla L$ in active physical space gives nullity. Section~\ref{sec:active} lifts it to the full weight space. Together with the null sets of Section~\ref{sec:flowmeasure} (stationary starts and strict saddles) and Proposition~\ref{prop:basic}, this proves Theorem~\ref{thm:global}. \hfill$\square$

\subsection{Proof of Corollary~\ref{cor:conj}}\label{sec:conjproof}

\begin{proof}
Conjecture 41(a) of~\cite{BRTW} asks for the statement of their Theorem 39(b) at $N>2$, with no rank requirement on $YX^T$. Equations (2) and (5) of~\cite{BRTW} give exactly $L$ and the physical Euclidean factor flow here. The assertion concerns global minimization over all tuples, including bottlenecks, with almost every initialization in the full weight space. Theorem~\ref{thm:global} gives precisely this conclusion for every $X$ with $XX^T$ invertible and every $Y$.

For~\cite{CLC} write $\ell$ for the number of hidden layers and $N=\ell+1$. Its dimension and rank hypotheses are $\mathsf m\ge d_x=p_0\ge d_y=p_N$, all hidden widths at least $d_y$, and $X,Y$ of full row ranks $d_x,d_y$. Write
\[
 X=U_X[S_X\ 0][V_X^1\ V_X^2]^T,\qquad
 \bar Y=YV_X^1=U_Y\Sigma_Y V_Y^T .
\]
Here $S_X$ is positive diagonal, $V_X^1$ has $d_x$ columns and the singular bases are orthogonal. Assumption 3 says $\bar Y\bar Y^T$ has distinct positive eigenvalues. In particular $\Sigma_Y=[S_Y\ 0]$ has full row rank. This uses the positivity in Assumption 3 and not only the row ranks of $X$ and $Y$ in Assumption 2.

By equations (2) to (4) and Definition 2.1 of~\cite{CLC}, the state has
\[
 \bar W_1=W_1 U_X S_X V_Y,\qquad
 \bar W_N=U_Y^T W_N,\qquad \bar W_i=W_i\quad(1<i<N).
\]
The original loss equals $\tfrac12|YV_X^2|^2+\tfrac12|\bar W_N\cdots\bar W_1-\Sigma_Y|^2$. Differentiating in each factor gives equation (6) of~\cite{CLC},
\[
 \dot{\bar W}_i=(\bar W_N\cdots\bar W_{i+1})^T
 (\Sigma_Y-\bar W_N\cdots\bar W_1)(\bar W_{i-1}\cdots\bar W_1)^T .
\]
This uses the sum of Frobenius metrics on the barred weights. Pulled back to the original weights the first squared line element is $|dW_1 U_X S_X|^2$, generally different from $|dW_1|^2$. Indeed, if $A_X=U_X S_X V_Y$, then $A_X A_X^T=XX^T$, and the first metric pairs variations $B,C$ by $\langle B XX^T,C\rangle$. Thus the first original velocity under this flow is $-\nabla_{W_1}L\,(XX^T)^{-1}$. Theorem~\ref{thm:global} with identity input $I_{d_x}$ and target $\Sigma_Y$ gives exactly the barred flow for $\ell\ge1$. Equivalently one can take whitened data $(X',Y')=(V_Y^T(V_X^1)^T,U_Y^TY)$, for which $X'(X')^T=I$ and $Y'(X')^T=\Sigma_Y$. The effective minimum is zero because every hidden width is at least $d_y$. Undoing the transformations gives product $U_Y\Sigma_Y V_Y^T S_X^{-1}U_X^T=YX^T(XX^T)^{-1}$ in original variables. The linear state transformation is invertible and preserves nullity in both directions. By Proposition~\ref{prop:basic} every barred trajectory converges to a critical point, so the union of the basins of the nonminimizing critical points is null.

For the almost-every-data formulation in Section 1 of~\cite{CLC}, at the stated dimensions the rank failures are polynomial null sets. For each full row rank $X$ the map $Y\mapsto YV_X^1$ is onto, and a zero determinant or repeated eigenvalue of $\bar Y\bar Y^T$ is detected by its determinant or characteristic discriminant, nonzero for a rectangular diagonal example with distinct positive entries. The Gram matrix equals $YX^T(XX^T)^{-1}XY^T$, so these tests are measurable jointly. Fubini's theorem gives the assertion for almost every data pair.
\end{proof}

%% file: appF.tex
\section{Proof of Theorem~\ref{thm:local}: local decay rates}\label{app:F}

In this appendix $N\ge3$, all widths equal $n\ge1$, $X=I_n$ and $Y=M$ is an invertible real $n\times n$ matrix. Then $d=n$, $S=I$, $Q_X=I$, $c_X=0$, $\rho=n$ and $F=W_N\cdots W_1$, $L=\tfrac12|F-M|^2$. The minimum is zero. A critical point is bad if $F\ne M$. A critical point is \emph{non-strict} if its Hessian is positive semidefinite. A layer $W_i$ is singular at a point if $\operatorname{rank}W_i<n$.

No assumption beyond Proposition~\ref{prop:basic} is used in this appendix. In particular Theorem~\ref{thm:NO} is not used.

\subsection{The residual loss at a non-strict bad point}\label{sec:resloss}

Let $q$ be a non-strict bad critical point and $r=\operatorname{rank}F(q)$. By Section~\ref{sec:retained} the orthogonal projections $\Pi,\Theta$ onto the column space of $W_N\cdots W_2$ and the row space of $W_{N-1}\cdots W_1$ satisfy $F=\Pi M=M\Theta$. Both projections have rank $r$ by invertibility of $M$. Thus $r=n$ implies $F=M$, so $r<n$. In the bases of Section~\ref{sec:retained} one has $M=\operatorname{diag}(\Lambda,T)$ and $F=\operatorname{diag}(\Lambda,0)$, where $\Lambda=\operatorname{diag}(s_i)$ and $T=\operatorname{diag}(t_j)$ are positive diagonal matrices of sizes $r$ and $m=n-r\ge1$. In particular $T=D$ is invertible.

Use the coordinates $(u,z,X_1,\ldots,X_N)$ of Section~\ref{sec:productcoords} centred at $q$, where each $X_i$ is a real $m\times m$ matrix. By Section~\ref{sec:slice}, at a non-strict point $t_j\le s_i$ for all pairs if $0<r<n$, and the slice at tied values is used. In these coordinates, by~\eqref{eq:loss-chart},
\[
 \Psi=X_N\cdots X_1,\qquad
 U(u,b)=L(W)=\tfrac12|u|^2+\tfrac12|\Psi+w(u)-T|^2,\qquad
 f(b)=U(0,b)=\tfrac12|\Psi-T|^2,
\]
with $b=(z,X_1,\ldots,X_N)$ and $w(u)=u_{21}(\Lambda+u_{11})^{-1}u_{12}$. For $r=0$ the coordinates are $X_i=W_i$ in the chosen outer bases, $T=M$ in those bases, and $u,z$ are omitted.

The layers are related to the residual factors by $\operatorname{rank}W_i=r+\operatorname{rank}X_i$. Indeed for $r>0$ each layer has the form $C_i=\begin{pmatrix}I&0\\ \gamma&I\end{pmatrix}\begin{pmatrix}A_i&0\\0&\Delta_i\end{pmatrix}\begin{pmatrix}I&\beta\\0&I\end{pmatrix}$ with invertible $A_i$ and invertible outer factors, and $\Delta_i=X_i(I+\gamma_{\mathcal F_{i-1}}\beta_i)$ by~\eqref{eq:Xi}, where $I+\gamma_{\mathcal F_{i-1}}\beta_i$ is invertible near the centre. For $r=0$ it is immediate. At the centre $q$ the singular layers of $W$ are therefore exactly the singular factors $X_i(q)$. Let $k$ be their number, as in Theorem~\ref{thm:local}.

Since $\Psi(q)=0$ and $m\ge1$, at least one factor $X_i(q)$ is singular, so $k\ge1$.

At the centre $u=0$ and $\Psi=0$. By Section~\ref{sec:slice}, $U_{uu}$ is positive definite nearby, $U_u(0,b)=0$ identically, so $U_{ub}(0,b)=0$, and all nearby critical points have $u=0$ and $\nabla f=0$. Uniform positive definiteness and $U_u(0,b)=0$ give
\begin{equation}\label{eq:Uu}
 |U_u(u,b)|\ge c_0|u|
\end{equation}
by integrating in the direction $u$ and pairing with $u$. Also $U_b=\nabla f+O(|u|^2)$ and $U=f+O(|u|^2)$, since $U_{bu}(0,b)=0$ and $U-f=\tfrac12|u|^2+\langle\Psi-T,w\rangle+\tfrac12|w|^2$. Because $q$ is critical with positive semidefinite Hessian, congruence of Hessians at critical points and the block decomposition $\operatorname{diag}(U_{uu},\nabla^2f)$ give $\nabla^2 f(q)\ge0$. Since $\Psi-T$ stays invertible near $q$, the first residual gradient block $(X_N\cdots X_2)^T(\Psi-T)$ forces $\Psi=0$ at every nearby critical point. The same holds for $r=0$.

\subsection{Reduction to the singular layers}\label{sec:singular}

Cut the ordered chain $X_N\cdots X_1$ immediately after each singular factor except the last, giving $k$ consecutive groups each containing one such factor. In group $j$ replace this factor by the group product $A_j$, retaining the other factors as passive variables. If $A_j=B_jX_{i_j}C_j$, both surrounding products are invertible near $q$ and the inverse is $X_{i_j}=B_j^{-1}A_jC_j^{-1}$. Empty products are identities. This is a smooth coordinate change with bounded derivative and inverse derivative on a smaller neighbourhood. It leaves $u$ fixed and gives $\Psi=A_k\cdots A_1$.

If $k=1$ the gradient in $A_1$ at zero product is $-T\ne0$, so $q$ is not critical. If $k=2$ the two gradient blocks $A_2^T(\Psi-T)$ and $(\Psi-T)A_1^T$ force $A_1=A_2=0$ at $q$. The quadratic part on those variables is then $-\langle T,B_2B_1\rangle$ in variations $B_1,B_2$. Taking $B_1=I$ and $B_2=\pm T$ gives both signs, contrary to non-strictness. Thus $k\ge3$. Trivially $k\le N$.

\subsection{A cyclic trace estimate}\label{sec:cyclic}

For arbitrary $m\times m$ real matrices $A_i$, $k\ge2$, put $P_0=\operatorname{tr}(A_k\cdots A_1)$. On $k$ copies of $\mathbb R^m$ let $C$ carry vertex $i-1$ to vertex $i$ by $A_i$, with indices modulo $k$. The diagonal blocks of $C^k$ are cyclic rotations of the product, each with trace $P_0$. Since the modulus of a trace is at most $m$ times the spectral radius, $\rho(C)^k\ge |P_0|/m$. In $C^{k-1}$ the block from $i$ to $i-1$ is the product omitting $A_i$ in cyclic order. By differentiating the trace this is the transpose of the $i$th gradient block. These positions account for the whole matrix. Hence
\[
 |\nabla P_0|=|C^{k-1}|\ge\|C^{k-1}\|\ge\rho(C)^{k-1}
 \ge (|P_0|/m)^{1-1/k}.
\]
Replacing $A_1$ by $-A_1 T^T$ is an invertible linear change with bounded inverse, giving by cyclicity and the chain rule
\begin{equation}\label{eq:cyclic}
 |P|^{1-1/k}\le C_T |\nabla_A P|,\qquad P=-\langle T,\Psi\rangle .
\end{equation}

\subsection{The full gradient}\label{sec:fullgrad}

Put $\theta=1-1/k$, $g_A=\nabla_A f$, $e_f=f-f(q)=P+|\Psi|^2/2$, writing $f(q)$ for the residual value at the centre. The first gradient block is $(A_k\cdots A_2)^T(\Psi-T)$. The inverse of $\Psi-T$ is locally bounded, so
\[
 |A_k\cdots A_2|\le C|g_A|,\qquad |\Psi|\le C|g_A|,\qquad
 |\nabla_A P|=|g_A-(D_A\Psi)^T\Psi|\le C|g_A|.
\]
The last estimate uses local boundedness of the product derivative. Since $2\theta\ge1$ and $g_A$ vanishes at $q$, shrinking gives
\[
 |e_f|^\theta\le |P|^\theta+C|g_A|^{2\theta}\le C|g_A|\le C|\nabla f|.
\]
For the final inequality use $g_A=(D_A X)^T\nabla_X f$ with the passive variables fixed.

In the original $(u,b)$ coordinates,~\eqref{eq:Uu} and the relations $U_b=\nabla f+O(|u|^2)$, $U=f+O(|u|^2)$ give
\[
 |U-U(q)|^\theta\le C(|\nabla f|+|u|^{2\theta})
 \le C(|U_b|+|U_u|)\le C|\nabla L|.
\]
The last inequality uses bounded coordinate derivatives. With $u$ absent the residual bound already gives the conclusion. This proves the first assertion of Theorem~\ref{thm:local}, with $c$ and the neighbourhood depending on $q$.

\subsection{Time and distance}\label{sec:timedist}

For a nonstationary solution converging to $q$, $e>0$ and on a sufficiently late tail
\[
 -e'=|\nabla L|^2\ge c^2 e^{2\theta},\qquad
 -(e^{1-\theta})'=(1-\theta)e^{-\theta}|\nabla L|^2
 \ge c(1-\theta)|\dot W|.
\]
Integrating the first inequality from a tail time $t_0$ gives
\[
 e(t)^{-(2\theta-1)}\ge e(t_0)^{-(2\theta-1)}
                  +(2\theta-1)c^2(t-t_0).
\]
Here $2\theta-1=(k-2)/k>0$. Integrating the second to infinity bounds the remaining length by $(k/c)e(t)^{1/k}$, which also bounds the distance. These give the asserted rates. For a stationary solution both quantities vanish. Restricting to $|L-L(q)|\le1$ permits the larger exponent $1-1/N$ and the same integrations with $N$.

\subsection{Sharpness}\label{sec:sharp}

For any fixed $M$ use orthonormal outer bases in which $M=T$ is positive diagonal. Take the first $k$ factors zero at $q$ and the others identity. Every term in the first two product derivatives still has a zero factor, so $q$ is a bad critical point with zero Hessian. For $s>0$ put $W_1=-sI$, $W_i=sI$ for $2\le i\le k$, and keep the other factors equal to $I$. Then
\[
 L(W)-L(q)=s^k\operatorname{tr}T+\tfrac n2s^{2k},\qquad
 |\nabla L(W)|^2=|T+s^k I|^2\big(k s^{2k-2}+(N-k)s^{2k}\big).
\]
Indeed the product variation in each slot is the slot variation times the signed product of all other scalars. The gradient therefore has order $s^{k-1}$ and the positive excess order $s^k$. For any smaller exponent the ratio of the gradient norm to that power of the excess tends to zero. This proves sharpness for each $k$ in the stated range. \hfill$\square$

%% file: appG.tex
\section{Proof of Theorem~\ref{thm:rank}: the rank test for Morse-Bott minimizers}\label{app:G}

We use the notation of Theorem~\ref{thm:rank}: $d=\operatorname{rank}X$, $d_0=d$, $d_i=p_i$ for $i\ge1$, $D_*=\sum_{i=1}^N d_id_{i-1}$, $D_{\rm in}=p_1(p_0-d)$, $\rho=\operatorname{rank}(YX^T)$, $\underline d=\min_{0\le i\le N}d_i$, $R=\min(\underline d,\rho)$, and for a global minimizer the prefix and suffix ranks $l_i,s_i$ and the numbers $m_i,n_i,h_i$. Here $\Pi_X$ is the orthogonal projection onto the row space of $X$.

\subsection{Reduction and the saturated case}\label{sec:saturated}

For $d=0$ the claims follow from constant loss. Let $d>0$. By Section~\ref{sec:active}, choose an orthonormal frame $U$ for $\operatorname{im}X$ and set $Z=U^TX$, $S=ZZ^T>0$, $Q_X=Z^TS^{-1/2}$, $M=YQ_X$. Then $Q_X^TQ_X=I$, $Q_XQ_X^T=\Pi_X$, $YX^T=MS^{1/2}U^T$ and $Y\Pi_X=MQ_X^T$. Thus $M$ has rank $\rho$ and the indicated positive singular values. Since $\operatorname{rank}M=\rho\le\min(d,d_N)$, the number $R$ equals $\min(\rho,d_1,\ldots,d_{N-1})$ of Section~\ref{sec:active}. The physical active tuple is $B=(W_1U,W_2,\ldots,W_N)$. The other $D_{\rm in}$ coordinates are constant and free. In algebraic layers $C_1=B_1 S^{1/2}$, $C_i=B_i$ for $i>1$,
\[
 F=C_N\cdots C_1,\qquad L=c_X+\tfrac12|F-M|^2 .
\]
By~\eqref{eq:minval} the minimum is $c_X+\tfrac12\sum_{j>R}\sigma_j(M)^2$. At a minimum $F$ retains the first $R$ positive singular values, allowing choices within ties, by the critical product description of Section~\ref{sec:retained} and this minimum formula. In particular $l_N=R$. At depth one this follows directly from $F=M$. From now on we write $r=R$ for the rank of $F$ at the minimizer under consideration.

All solutions exist globally, are bounded, have finite length and converge to a critical point by Proposition~\ref{prop:basic}. We work in active space and lift null sets by Fubini. Smooth charts and inverse time maps preserve nullity locally, as in Section~\ref{sec:flowmeasure}. Countably many local pieces suffice throughout.

Write $f=L-\min L$. In coordinates $B=\chi(\xi)$ we also write $f$ for the pullback. The velocity is $-G\nabla_\xi f$ with $G=((D\chi)^TD\chi)^{-1}$. On smaller coordinate boxes the two gradient norms are comparable. Hessians at critical points transform by congruence. Constants $c,C>0$ may vary, and $\asymp$ denotes two-sided bounds by positive constant multiples.

At depth one the active loss has positive definite Hessian and
\[
 B_1(t)-MS^{-1/2}=(B_1(0)-MS^{-1/2})e^{-tS}.
\]
The Hessian rank is $dd_N$ and no pair~\eqref{eq:pair} exists. In the saturated case $r(d+d_N-r)=dd_N$ and $e=0$. In the unsaturated case~\eqref{eq:hess-kernel} equals $dd_N-r(d+d_N-r)-(d-r)(d_N-r)=0$. For $N=1$ and $d>0$ the formula above also gives $L-\min L\le Ce^{-ct}$ and exponential convergence of the active variables, the passive variables being constant, and the limit is Morse-Bott since the Hessian in the active variables is positive definite. For $d=0$ the loss is constant and every solution is stationary. This proves Theorem~\ref{thm:main} for $N=1$ and for $d=0$. Henceforth $d>0$ and $N\ge2$.

At a minimum choose singular bases so that $F_*=\operatorname{diag}(\Lambda,0)$ and $M=\operatorname{diag}(\Lambda,T)$ with $\Lambda=\operatorname{diag}(\sigma_1,\ldots,\sigma_r)$ and $T$ the remaining rectangular diagonal block. Use the product coordinates of Section~\ref{sec:productcoords}. The construction there needs only that the retained block is invertible and the central product has this form. There are independent residual layers $X_i:E_{i-1}\to E_i$ on spaces of dimensions $b_i=d_i-r$, passive coordinates and
\[
 u=(u_{11},u_{12},u_{21})=(F_{11}-\Lambda,F_{12},F_{21}),\quad
 w(u)=u_{21}(\Lambda+u_{11})^{-1}u_{12},\quad \Psi=X_N\cdots X_1,
\]
with
\[
 L-c_X=\tfrac12|u|^2+\tfrac12|\Psi+w(u)-T|^2 .
\]
Here $|u|^2$ is the sum of the three squared block norms, and $\Psi$ is the Schur complement of $F_{11}$. At the centre $u=\Psi=0$. For $r=0$ use $X_i=C_i$ and omit $u,w$.

We record the ranks in these coordinates. For $r>0$ let $\Xi_i$ be the lower unit block triangular matrix with lower left block $(\mathcal F_i)_{21}(\mathcal F_i)_{11}^{-1}$ for the prefix $\mathcal F_i=C_i\cdots C_1$, and $\Xi_0=I$. Then $\Xi_i^{-1}C_i \Xi_{i-1}$ is upper block triangular with invertible leading block and lower diagonal block $X_i$. Indeed it takes the leading plane to the leading plane by the prefix identity. If $C_i$ has blocks $a,b',c',e'$ and the preceding slope is $\gamma$, its lower diagonal block is
\[
 e'-(c'+e'\gamma)(a+b'\gamma)^{-1}b'
 =(e'-c'a^{-1}b')(I+\gamma a^{-1}b')^{-1},
\]
where the equality follows by multiplying on the right by $I+\gamma a^{-1}b'$. This is the residual coordinate of Section~\ref{sec:productcoords}. Products telescope and an invertible leading block contributes exactly $r$ to the rank by column elimination. Likewise $C_N\cdots C_{i+1}=\Xi_NU_N\cdots U_{i+1}\Xi_i^{-1}$ with $U_j=\Xi_j^{-1}C_j\Xi_{j-1}$, so its rank is $r$ plus the rank of $X_N\cdots X_{i+1}$. Right multiplication by $S^{1/2}$ does not affect prefix ranks. Consequently at all minima in this chart the residual prefix and suffix ranks are $l_i-r,s_i-r$, including the empty products. This also holds directly for $r=0$.

If $\underline d\le\rho$, some $b_i=0$, hence $\Psi\equiv0$. The Hessian in $u$ consists of squares and the pairs
\[
 x^2+y^2-2(\sigma_j/\sigma_i)xy,\qquad
 x=(u_{21})_{j-r,i},\quad y=(u_{12})_{i,j-r},\quad i\le r<j\le\rho,
\]
by expanding $-\langle T,w(u)\rangle$ to second order. The ratios are at most one. For each equality impose $x+y=0$ on a slice and introduce a simultaneous rotation in the corresponding input and output planes as in Section~\ref{sec:slice}, which uses only the block forms of $F_*$ and $M$. Indeed the rotations preserve $M$ under left and transposed right action and hence preserve the loss when applied to the two outer algebraic layers. Composing them in fixed order gives derivative $(\sigma_i,\sigma_i)$ in each corresponding pair at zero angles, with zero variation in the other pairs. The missing half-sums thus have invertible diagonal derivative, so the inverse function theorem supplies coordinates. The loss is independent of the angles and passive variables. On the slice its $u$ Hessian is positive definite near zero and its derivative vanishes at zero. Integration along rays gives $u=0$ as the exact critical set there. At the centre each pair with equal singular values contributes rank one instead of two to the form in $u$, and all other entries of $u$ contribute full rank, so the Hessian has rank $\dim u-e=r(d+d_N-r)-e$. This proves the saturated assertion of Theorem~\ref{thm:rank}.

\subsection{Residual coordinates and the rank test}\label{sec:residualcoords}

Suppose $\rho<\underline d$, so $T=0$ and
\[
 f=\tfrac12|u|^2+\tfrac12|\Psi+w(u)|^2 .
\]
Fix a minimum $q$ as centre. A star on a layer denotes evaluation there. Write $\mathsf T_i=X_i^*\cdots X_1^*$, $\mathsf S_i=X_N^*\cdots X_{i+1}^*$, with identity empty products. Their ranks are $a_i=l_i-r$ and $c_i=s_i-r$. Since $\mathsf S_i\mathsf T_i=0$, $h_i=b_i-a_i-c_i\ge0$. Monotonicity gives $m_i=a_{i-1}-a_i\ge0$ and $n_i=c_i-c_{i-1}\ge0$.

\begin{lemma}\label{lem:rescoords}
There are smooth local coordinates with
\begin{equation}\label{eq:Rform}
 \Psi=\mathcal C_g(y+\mathcal R),\qquad \mathcal C_g\zeta=G_N \zeta G_0^{-1},\qquad
 \mathcal R_{ji}=B_j' \mathsf K_{j-1}\cdots \mathsf K_{i+1} A_i\quad(j>i).
\end{equation}
Here column groups have sizes $m_i$ and row groups sizes $n_j$. The variable $y$ ranges freely over blocks $j\le i$ and is zero elsewhere, while $\mathcal R$ vanishes for $j\le i$. The independent maps $A_i:\mathbb R^{m_i}\to\mathbb R^{h_i}$ and $B_j':\mathbb R^{h_{j-1}}\to\mathbb R^{n_j}$ vanish at the centre, and $\mathsf K_i:\mathbb R^{h_{i-1}}\to\mathbb R^{h_i}$ are free near their central values. The invertible $G_i$ depend only on separate coordinates $g$. At any nearby minimum with the same prefix and suffix ranks all $A_i,B_j'$ vanish.
\end{lemma}

\begin{proof}
Put $\mathcal U_i=\operatorname{im}\mathsf T_i$. Choose complements $\mathcal Z_i$ to $\mathcal U_i$ backwards from $\mathcal Z_N=E_N$ such that $X_i^* \mathcal Z_{i-1}\subset \mathcal Z_i$. Indeed $X_i^* \mathcal U_{i-1}=\mathcal U_i$, so from any representative modulo $\mathcal U_{i-1}$ one can subtract a vector of $\mathcal U_{i-1}$ to cancel the $\mathcal U_i$ component of its image. Lift a quotient basis this way. Set $\mathcal H_i=\mathcal Z_i\cap\ker \mathsf S_i$. These spaces map into one another and have dimensions $h_i$ since $\mathsf S_i$ kills $\mathcal U_i$. Choose complements $\mathcal O_i$ of $\mathcal H_i$ in $\mathcal Z_i$ forwards from $\mathcal O_0=0$, containing $X_i^*\mathcal O_{i-1}$. This is possible because $\mathsf S_iX_i^*=\mathsf S_{i-1}$ is injective on $\mathcal O_{i-1}$. Thus the central layers are block diagonal in the splittings
\[
 E_i=\mathcal U_i\oplus \mathcal H_i\oplus \mathcal O_i
\]
with surjections on $\mathcal U$ and injections on $\mathcal O$.

In $E_0$ choose an orthonormal basis adapted to the increasing kernels of $\mathsf T_i$, group $i$ spanning the orthogonal increment at step $i$. The images of the surviving groups form bases of $\mathcal U_i$, so the maps $\mathsf D_i$ on $\mathcal U$ delete group $i$. In $E_N$ choose an orthonormal basis adapted to the increasing images of $\mathsf S_j$, group $j$ spanning the increment at $j$. Lift these bases by the isomorphisms $\mathsf S_i|_{\mathcal O_i}$ onto $\operatorname{im}\mathsf S_i$. Thus the maps $\mathsf J_i$ on $\mathcal O$ include the old groups into the first $i$ groups. Use arbitrary fixed bases of $\mathcal H_i$.

Parametrize the layers by
\[
 X_i=G_i
 \begin{pmatrix}
 \mathsf D_i&0&0\\
 \widehat A_i&\mathsf K_i&0\\
 C_i'&\widehat B_i&\mathsf J_i
 \end{pmatrix}
 G_{i-1}^{-1},\qquad G_i=I+g_i\quad(0\le i\le N),
\]
where $\widehat A_i$ has just the group $i$ columns $A_i$ and $\widehat B_i$ just the group $i$ rows $B_i'$, all other entries being zero. The $C_i'$ are unrestricted. Initially $g,A,B',C'$ vanish.

We verify local invertibility after a linear restriction of $g$. In block $(V,W)$ the derivative from basis changes is
\[
 g_i^{VW} X_i^{*,WW}-X_i^{*,VV}g_{i-1}^{VW}.
\]
Here $X_i^{*,VV}$ denotes the central diagonal block on the summands labelled $V$. These equations are independent for distinct block positions. Project onto all entries missing from the free layer variations. For row $\mathcal U$ solve the equations backwards from $g_N^{\mathcal UW}=0$, lifting by the surjection $\mathsf D_i$. For column $\mathcal O$ outside that row solve forwards from $g_0^{V\mathcal O}=0$ by extending a prescribed map on $\operatorname{im}\mathsf J_i$. For block $\mathcal H\mathcal U$ prescribe only the surviving columns of $g_i^{\mathcal H\mathcal U}\mathsf D_i-\mathsf K_i^*g_{i-1}^{\mathcal H\mathcal U}$, solving forwards from zero since $\mathsf D_i$ is an isomorphism there. For $\mathcal O\mathcal H$ prescribe only the old rows of $g_i^{\mathcal O\mathcal H}\mathsf K_i^*-\mathsf J_i g_{i-1}^{\mathcal O\mathcal H}$, solving backwards from zero since $\mathsf J_i$ identifies the old rows. This exhausts the missing entries. Restrict $g$ to a linear complement of the kernel of this projected map. Its projected derivative is now bijective, while the independent layer variations map identically onto the complementary entries. The full derivative is therefore bijective. The inverse function theorem gives a smooth chart, including the endpoint changes of basis.

The intermediate $G_i$ cancel in the product. A direct transition from input group $i$ to output group $j$ through $C_k'$ is possible exactly for $j\le k\le i$. Its contribution is the corresponding subblock of $C_k'$. Their sum maps the $C'$ variables linearly onto all blocks $j\le i$ independently, since one can choose $k=i$ for each and the subblocks are distinct. Take this sum as $y$ and retain coordinates on the kernel of the linear map. A transition through $\mathcal H$ must enter at layer $i$ and leave at layer $j>i$ by the supports of the two hatted blocks. It gives exactly~\eqref{eq:Rform}. These exhaust the paths since $E_0=\mathcal U_0$ and $E_N=\mathcal O_N$. The two block spaces are orthogonal before applying $\mathcal C_g$. Their images intersect only in zero by invertibility, and $\mathcal C_g$ and its inverse are uniformly bounded on smaller boxes.

Finally compute ranks with the $G_i$ removed. In the prefix through layer $i$ the surviving columns project bijectively onto $\mathcal U_i$, while group $i$ projects to zero there. A column of group $i$ enters the $\mathcal H$ spaces only at layer $i$, since $\widehat A_k$ is supported on group $k$, so its $\mathcal H_i$ component is $A_i$. Rank $a_i$ forces these latter columns to vanish. In the suffix starting with layer $j$, the old output rows restrict bijectively to $\mathcal O_{j-1}$, while group $j$ restricts to zero there. Since $\widehat B_k$ is supported on group $k$, a row of group $j$ meets the $\mathcal H$ spaces only through layer $j$, so its $\mathcal H_{j-1}$ component is $B_j'$. Rank $c_{j-1}$ forces those new rows to vanish. The rank identities of Section~\ref{sec:saturated} apply at every minimum under consideration.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rank}]
At the centre $Dw=D\mathcal R=0$ and $y+\mathcal R=0$. The Hessian form is $|\delta u|^2+|\mathcal C_g\delta y|^2$ with $\mathcal C_g$ taken at $g=0$, so its rank is $\dim u+\dim y=r(d+d_N-r)+\sum_{j\le i}n_jm_i$. This proves~\eqref{eq:hess-kernel}. The minima solve $u=y=0$, $\mathcal R=0$ by disjointness. If~\eqref{eq:pair} has no solution then each block of $\mathcal R$ has a zero dimension along its path, so $\mathcal R\equiv0$. The Hessian in $(u,y)$ stays positive definite locally and these partial derivatives vanish at $(0,0)$ for all remaining coordinates. Integration along segments shows that the critical set is precisely $u=y=0$, with the asserted tangent space.

If~\eqref{eq:pair} holds, choose one such pair and send one input basis vector through nonzero vectors in the intervening $\mathcal H$ spaces to one output basis vector. This gives a nonzero polynomial entry of $\mathcal R$ in the free coordinates, regardless of the central $\mathsf K_i^*$. Its zero set is covered by finitely many smooth hypersurface pieces. Indeed at each zero choose a derivative of least order with nonzero value, which exists by the finite Taylor formula. Removing one differentiation gives a polynomial vanishing there with nonzero gradient. Use the regular zero loci of these finitely many polynomials. Thus in the free coordinates the minimum set is null and has strictly smaller dimension than~\eqref{eq:hess-kernel}, since a submanifold of full dimension would contain an open set. A Morse-Bott critical manifold would consist locally of minima and have dimension~\eqref{eq:hess-kernel}, which is impossible. In full weight space the $D_{\rm in}$ constant coordinates add $D_{\rm in}$ to the kernel dimension and to the local dimension and leave the Hessian rank unchanged. This proves Theorem~\ref{thm:rank}.
\end{proof}

%% file: appH.tex
\section{Proof of Theorem~\ref{thm:main} for $N\ge3$: exponential convergence}\label{app:H}

This appendix proves the statement for $N\ge3$ in Theorem~\ref{thm:main}, under the non-oscillation theorem (Theorem~\ref{thm:NO}), except where a lemma is stated without this assumption. It also contains the lemmas used in Appendix~\ref{app:I} for $N=2$. The notation of Appendix~\ref{app:G} is used; $W$ denotes the active tuple.

\subsection{Exponential convergence and exceptional limits}\label{sec:expl}

\begin{lemma}\label{lem:morsebott}
Convergence to a Morse-Bott global minimum implies both exponential bounds of Theorem~\ref{thm:main}. For a solution converging to any global minimum, exponential decay of the gap implies exponential convergence in position.
\end{lemma}

\begin{proof}
Near a Morse-Bott minimum straighten the minimum manifold to $v=0$ in coordinates $(v,z)$. The transverse Hessian is positive definite at the centre since the full Hessian is positive semidefinite with kernel exactly the tangent space. On a smaller box, integration from $v=0$ gives $f\asymp |v|^2$ and $\langle f_v,v\rangle\ge c|v|^2$. If the transverse space is zero the gap vanishes locally. Otherwise gradient comparison gives $\dot f=-|\nabla L|^2\le-cf$ on the tail. For the second assertion, on $[t+k,t+k+1]$ the length is at most $\sqrt{f(t+k)}$ by Cauchy-Schwarz and dissipation. Sum the geometric bound for integers $k\ge0$. Reduce the exponent if necessary and enlarge the prefactor on the initial compact interval.
\end{proof}

\begin{lemma}\label{lem:notMB}
The starts converging exponentially in position to global minima that are not Morse-Bott form a null set.
\end{lemma}

\begin{proof}
Work in active physical space. At each such minimum $q_0$, the chart of Lemma~\ref{lem:rescoords} places all nearby minima in the image of a null set in $k=\dim\ker D^2 L(q_0)$ variables, by setting $u=y=0$ and using the polynomial zero set in Section~\ref{sec:residualcoords}. On a smaller box this parametrization is Lipschitz. It suffices to control the dependence of a tail on its limit and its initial components in the positive Hessian space.

Fix rational $\beta>0$ and consider centres $q_0$ whose positive Hessian eigenvalues all exceed $2\beta$, allowing none. Split the physical space orthogonally into the positive space $E$ and kernel $H$ at $q_0$. Write the field as $Dx+e(x)$ with $D=-D^2L(q_0)$, using physical positions $x$. In a convex ball about $q_0$ within the chart arrange $\|De\|\le\epsilon$, $\|D^2e\|\le C$, where $3\epsilon/\beta<1/2$. Consider tails remaining in the ball, with global minimizing limits $q$ in its inner half and $|x(t)-q|\le \varkappa e^{-\beta t}$ for an integer $\varkappa$, measuring time from the start of the tail.

For two such tails set $\Delta q=q_1-q_2$ and $\Delta(t)=(x_1(t)-q_1)-(x_2(t)-q_2)$. Subtract the stationary equations to obtain
\[
 \dot \Delta=D \Delta+R_0,\qquad
 |R_0|\le\epsilon|\Delta|+C\varkappa e^{-\beta t}|\Delta q|.
\]
Indeed, integrate $De$ on the segments from $x_2$ to $x_1$ and from $q_2$ to $q_1$. The first averaged derivative multiplies $\Delta$ and the difference of the two averages multiplies $\Delta q$. Corresponding points have distance at most $\varkappa e^{-\beta t}$.

Use the finite norm $\|\Delta\|_*=\sup_{t\ge0}e^{\beta t/2}|\Delta(t)|$. The $E$ component is given by forward variation of constants with decay at least $2\beta$, and the $H$ component by $-\int_t^\infty (R_0)_H(s)\,ds$ since the difference tends to zero. The weighted integral bounds are $1/(2\beta-\beta/2)$ and $2/\beta$. Hence
\[
 \|\Delta\|_*\le |\Delta_E(0)|
 +\frac3\beta\big(\epsilon\|\Delta\|_*+C\varkappa|\Delta q|\big).
\]
Absorption gives $|x_1(0)-x_2(0)|\le C_\varkappa(|(x_1(0)-x_2(0))_E|+|\Delta q|)$ for the fixed ball and rate. Thus initial positions are a Lipschitz function on the realized subset of the parameters consisting of $x_E(0)$ and the $k$ chart coordinates of $q$. The latter range over a null set, so the product is null in the ambient dimension by Fubini, and so is the image.

For each $\beta$ cover the eligible centres by countably many inner half balls from this construction, using second countability. For any exponential tail one can choose rational $\beta$ below its rate and below half every positive eigenvalue at its limit. An integer time shift ensures residence in the selected ball, with some integer $\varkappa$. Countable union and time pullback prove the claim, including stationary solutions.
\end{proof}

\subsection{The level estimate}\label{sec:level}

\begin{lemma}\label{lem:level}
Let $\varpi$ be a polynomial on a Euclidean space and $\mathcal K$ a compact box or closed ball. For a real $l$ there are $\epsilon,c>0$ and $0\le\theta<1$ such that
\[
 |\nabla \varpi(x)|\ge c(\varpi(x)-l)^\theta
 \quad(x\in \mathcal K,\ 0<\varpi(x)-l<\epsilon).
\]
\end{lemma}

\begin{proof}
For each attained positive level $\varpi=l+s$ in $\mathcal K$ choose the lexicographically first minimizer $x(s)$ of $|\nabla \varpi|^2$ on that level. Compactness gives existence. Its graph is described by polynomial sign conditions with real quantifiers, by comparing with all other points on the same level.

We use the cylindrical decomposition, quantifier elimination and semialgebraic selection of Section~\ref{sec:semialg}. The cell functions there are locally simple roots of iterated derivatives of polynomials, hence real analytic by the analytic implicit function theorem, inductively over the variables, since the coefficients are analytic on the base cell.

It follows that either small positive levels are absent or all sufficiently small $s>0$ occur. In the latter case the selected coordinates are real analytic algebraic functions of $s$ on a small interval. Indeed with $s$ first, uniqueness forces graph steps in each coordinate, each a root of a nonzero polynomial over the preceding coordinates. Algebraicity follows by transitivity in the field of fractions of analytic functions on the interval. Each such bounded function is eventually monotone. For a nonconstant branch with irreducible polynomial relation $\varpi_0(s,y)$, both $\partial_y\varpi_0$ and $\partial_s\varpi_0$ are coprime to $\varpi_0$ over $\mathbb R(s)$, where $\varpi_0$ is taken irreducible in $\mathbb R[s,y]$. Indeed neither partial vanishes identically, each has lower degree in the differentiated variable and a primitive polynomial dividing a partial over $\mathbb R(s)$ would already divide it in $\mathbb R[s,y]$. Thus each can vanish on the branch only at finitely many $s$ by the polynomial B\'ezout identity over that field. Implicit differentiation gives the assertion.

Hence $\int_0^\epsilon |x'(s)|\,ds<\infty$ and
\[
 1=\langle\nabla \varpi(x(s)),x'(s)\rangle\le E(s)|x'(s)|,\qquad E(s)=|\nabla \varpi(x(s))|.
\]
The positive algebraic function $E$ satisfies $E(s)\asymp s^\theta$ for some rational $\theta$. Indeed in a nonzero polynomial relation for $E$, combine like terms. The two largest monomials in absolute value are comparable since their sum with the remaining terms is zero. Their ordering stabilizes after breaking ties, since a nonzero algebraic function has only finitely many zeros near zero by the constant term of its minimal polynomial. The two powers of $E$ must differ since distinct powers of $s$ alone are not comparable. Division gives the claimed power bound. Boundedness gives $\theta\ge0$, and integrability of $1/E$ gives $\theta<1$.
\end{proof}

The argument of Section~\ref{sec:finitelength} is the same level argument; Lemma~\ref{lem:level} is its form for a polynomial with an arbitrary level $l$.

\begin{lemma}\label{lem:slow}
Assume Theorem~\ref{thm:NO}. On a nonstationary trajectory converging to a global minimum $q$ without exponential gap decay, write $s=|W-q|$ and $a=|\nabla L(W)|$. Then $a=o(\sqrt f)$ and eventually
\begin{equation}\label{eq:slow}
 sa\le Cf,\qquad f/a^2\le Ct,\qquad s^2\le Ctf .
\end{equation}
\end{lemma}

\begin{proof}
Uniqueness gives $s,a,f>0$ at finite times. Under non-oscillation every eventually defined semialgebraic scalar function of position has an extended limit by applying the hypothesis to $-L$ and testing its rational sublevels (Section~\ref{sec:tame}). Otherwise some rational level between the lower and upper limits would be crossed arbitrarily late in both directions. In particular $a^2/f$ has a limit. A positive lower bound would give exponential gap decay by $\dot f=-a^2$, so the limit is zero.

Lemma~\ref{lem:level} gives $a\ge c f^\theta$ on the tail. If $\theta\le1/2$, then for $f\le1$ this gives $a^2\ge c^2 f$, already exponential. Thus $1/2<\theta<1$. Integration of $(f^{1-2\theta})'\ge c^2(2\theta-1)$ and $-(f^{1-\theta})'\ge c(1-\theta)a$ gives
\[
 f\le C t^{-1/(2\theta-1)},\qquad s\le \int_t^\infty a(\tau)\,d\tau\le C f^{1-\theta}.
\]
If the extended limit of $sa/f$ were infinite, for each fixed $\varkappa>0$ eventually
\[
 -(\log f)'=a^2/f\ge \varkappa a/s\ge-\varkappa(\log s)'
\]
since $|\dot s|\le a$. Integration gives $f\le C_\varkappa s^\varkappa$, contradicting the distance estimate for $\varkappa(1-\theta)>1$.

Next $\mathsf H=f/a^2$ has derivative along the field rational in position, with nonzero denominator on the tail. Hence $\dot{\mathsf H}$ has an extended limit. Its averages from a fixed time have the same limit, including infinite limits by eventual one-sided bounds, so $\mathsf H(t)/t$ has that limit. It cannot be negative. If it were infinite, then $-(\log f)'=1/\mathsf H=o(1/t)$, giving $f\ge c_\eta t^{-\eta}$ eventually for each $\eta>0$. This contradicts the preceding upper bound for $\eta<1/(2\theta-1)$. Thus $\mathsf H\le Ct$. Squaring $sa\le Cf$ and using this bound proves the last estimate.
\end{proof}

\subsection{Completion of the proof for $N\ge3$}\label{sec:complete}

\begin{proof}[Proof of Theorem~\ref{thm:main} for $N\ge3$]
By Theorem~\ref{thm:global}, almost every start converges to a global minimizer. By Lemmas~\ref{lem:morsebott} and~\ref{lem:notMB} it remains to exclude, up to a null set, convergence to a minimum without exponential gap decay.

A tail as in Lemma~\ref{lem:slow} has an unsaturated limit by Theorem~\ref{thm:rank} and Lemma~\ref{lem:morsebott}. In Lemma~\ref{lem:rescoords} put $\mathcal E=\Psi+w(u)$, so $2f=|u|^2+|\mathcal E|^2$. Then $|\Psi|=O(\sqrt f)$ since $w=O(|u|^2)$, and $|y|+|\mathcal R|=O(\sqrt f)$ by~\eqref{eq:Rform} and bounded inversion. Also
\[
 f_u=u+Dw(u)^T\mathcal E=u+O(\sqrt f\,|u|),\qquad |f_u|+|f_y|\le Ca .
\]
Thus $|u|=O(a)=o(\sqrt f)$ and
\[
 \langle \mathcal E,\mathcal C_g \mathcal R\rangle
 =|\mathcal E|^2-\langle \mathcal E,w(u)\rangle-\langle f_y,y\rangle
 =2f+o(f).
\]
Here the $y$ derivative pairs with $y$ as $\langle \mathcal E,\mathcal C_g y\rangle$.

At the current chart point $\xi$ vary all $A_i$ by $e^\tau A_i$ and all $B_j'$ by $e^{-\tau}B_j'$, fixing every other coordinate. Each product in~\eqref{eq:Rform} contains exactly one factor of each kind, so $\mathcal R,\Psi,\mathcal E$ and the loss are constant on the curve. In these slots the velocity at zero is $v=(A,-B')$ and the acceleration is $w_0=(A,B')$. The derivative of $\mathcal R$ on $w_0$ is $2\mathcal R$ since varying the entrance alone contributes $\mathcal R$ and varying the exit alone contributes another $\mathcal R$. Twice differentiating the constant loss therefore gives
\[
 0=D_\xi^2 f[v,v]+D_\xi f[w_0]
   =D_\xi^2 f[v,v]+2\langle \mathcal E,\mathcal C_g \mathcal R\rangle .
\]
Both groups vanish at $q$, so $|v|\le Cs$ by local smooth inversion. In physical space the chain rule gives
\[
 D^2 L[D\chi\,v,D\chi\,v]
 =D_\xi^2f[v,v]-\langle\nabla L,D^2\chi[v,v]\rangle
 =-4f+o(f),
\]
since the correction is $O(as^2)=O(fs)=o(f)$ by~\eqref{eq:slow}. In particular $D\chi\,v\ne0$ eventually. Its norm is at most $Cs$, whence
\[
 \lambda_{\max}(-D^2 L(W(t)))\ge c f/s^2\ge c'/t .
\]
The limit of this eigenvalue is zero by continuity, the lower bound and positive semidefiniteness of the limiting loss Hessian. The field is the gradient of the polynomial $-L$ and the orbit is bounded. The null-set Theorem~\ref{thm:poly} therefore excludes these starts up to a null set. Lemmas~\ref{lem:morsebott} and~\ref{lem:notMB} now prove both conclusions.
\end{proof}

%% file: appI.tex
\section{Proof of Theorem~\ref{thm:main} for two layers}\label{app:I}

No non-oscillation hypothesis is used in this appendix. The notation of Appendices~\ref{app:G} and~\ref{app:H} is used, with $N=2$.

At depth two every nonglobal critical point is a strict saddle by Lemma~\ref{lem:psd} and its depth-two consequence stated after it. Indeed a nonglobal critical point with positive semidefinite Hessian would have a positive residual hidden width and its empty middle product would be zero, impossible for an identity matrix. By Lemma~\ref{lem:strict} and Proposition~\ref{prop:basic}, almost every start converges to a global minimizer.

It suffices by Lemmas~\ref{lem:morsebott} and~\ref{lem:notMB} to exclude nonexponential convergence to minima failing the rank test. Fix one such centre and restrict limits to minima of the same prefix and suffix ranks in a small chart there. Formula~\eqref{eq:Rform} has just one possible remaining block
\[
 \mathcal R=BA,\qquad A=A_1,\quad B=B_2',
\]
where in this appendix $B$ denotes the exit matrix. All three dimensions of the product are positive by~\eqref{eq:pair}. Set $x=(A,B)$ and let $z$ collect the coordinates other than $x,u,y$. At every limit under consideration $x=0$ by Lemma~\ref{lem:rescoords}.

\subsection{A quartic estimate}\label{sec:quartic}

For $u=0$ minimize $\tfrac12|\mathcal C_g(y+\mathcal R)|^2$ over $y$. With $\mathcal C^{(1)},\mathcal C^{(2)}$ the restrictions of $\mathcal C_g$ to the two block spaces, the solution is
\[
 y_* = -((\mathcal C^{(1)})^T\mathcal C^{(1)})^{-1}(\mathcal C^{(1)})^T\mathcal C^{(2)} \mathcal R.
\]
Omit this term if $y$ is absent. With $v=(u,y-y_*)$ and $\zeta=(x,z)$, the section $v=0$ satisfies
\[
 f_v(0,\zeta)=0,\qquad f(0,\zeta)=F_z(x)=\tfrac12\langle BA,\mathsf N(z)BA\rangle .
\]
Indeed $Dw(0)=0$ and $\mathsf N=(\mathcal C^{(2)})^T(I-\Pi_1)\mathcal C^{(2)}$ for the orthogonal projection $\Pi_1$ onto $\operatorname{im}\mathcal C^{(1)}$. This matrix is positive definite by the disjoint ranges in Lemma~\ref{lem:rescoords}. It is smooth in $z$ and independent of $x$. Since $y_*$ is linear in $\mathcal R$ with $D\mathcal R=0$ at the centre, the shift has identity derivative there. Thus $f_{vv}$ is positive definite at the centre by Section~\ref{sec:residualcoords} and uniformly so after shrinking. Call $v$ the fast variables and $\zeta$ the slow variables. If the fast space is zero, omit all fast blocks and changes involving them. All estimates below are local on smaller boxes.

\begin{lemma}\label{lem:quartic}
In this chart the physical gradient satisfies $|\nabla L|\ge c f^{3/4}$. On any nonstationary tail converging to a minimum in the chart,
\[
 f(t)\le Ct^{-2},\qquad \text{remaining physical length}\le C f(t)^{1/4}.
\]
\end{lemma}

\begin{proof}
Write $\varsigma=|BA|>0$. Let $Q_A$ project onto the left singular directions of $A$ with singular values greater than $\sqrt\varsigma$. Then $|(I-Q_A)A|\le C\sqrt\varsigma$ and $|BQ_A|\le\sqrt\varsigma$. For the latter, in a singular decomposition with left vectors $u_i$ one has $\varsigma^2=\sum_i\sigma_i^2|Bu_i|^2$. The variation
\[
 (\delta A,\delta B)=((I-Q_A)A,BQ_A)
\]
gives $\delta(BA)=BA$ and hence $D_x F_z[\delta x]=2F_z$. Since $F_z\asymp \varsigma^2$ this proves $|\nabla_x F_z|\ge c F_z^{3/4}$, also true for $\varsigma=0$.

Integration in $v$ gives $|f_v|\ge c|v|$, $f\le F_z+C|v|^2$ and $|f_x-\nabla_x F_z|\le C|v|$. Thus $f^{3/4}\le C(F_z^{3/4}+|v|^{3/2})\le C|\nabla L|$ by metric comparison. The bounds follow by integrating $(f^{-1/2})'\ge c$ and $-(f^{1/4})'\ge c|\nabla L|$.
\end{proof}

\subsection{The rescaled limit}\label{sec:rescaled}

Write $G$ for the inverse metric in the chart. Replace $\zeta$ by
\[
 \zeta-G_{\zeta v}(0,\zeta)G_{vv}(0,\zeta)^{-1}v .
\]
This is locally invertible by its triangular derivative on the section. It fixes the section and makes the new inverse metric block diagonal there, since under a coordinate change with derivative $J$ it becomes $JGJ^T$. Keep the notation $(v,\zeta)$ and $G$ for the new variables and inverse metric. A constant linear change of $v$ makes $G_{vv}$ the identity at the centre. Put $r_0=|x|$, $\mathcal F(\zeta)=F_z(x)$ and $g=\nabla_{\zeta}\mathcal F$. Homogeneity gives
\[
 |g|=O(r_0^3),\quad \|Dg\|=O(r_0^2),\quad |\nabla_z\mathcal F|=O(r_0^4).
\]
The new $f_v(0,\zeta)$ is a smooth matrix times $g$ by the chain rule. Its $\zeta$ derivative is $O(r_0^2)$. The fast Hessian at the centre remains positive definite since before the change the full Hessian there was supported on $v$ alone.

Write $(\mathsf P,\mathsf Y)$ for the fast and slow components of the coordinate velocity in $(v,\zeta)$. For some $\kappa>0$ one has
\begin{equation}\label{eq:I5}
 \begin{aligned}
 &\operatorname{sym}\mathsf P_v\le-\kappa I,\qquad
 \mathsf P(0,\zeta)=O(r_0^3),\\
 &\mathsf Y(0,\zeta)=-G_{\zeta\zeta}(0,\zeta)g,\qquad
 \|\mathsf P_{\zeta}(0,\zeta)\|+\|\mathsf Y_v(0,\zeta)\|=O(r_0^2).
 \end{aligned}
\end{equation}
Here $\operatorname{sym}D=(D+D^T)/2$. The first bound follows by continuity from $\mathsf P_v=-f_{vv}$ at the centre. The section identities follow from the block diagonal inverse metric. Differentiating $\mathsf P$ along the section gives the stated bound. In $\mathsf Y_v$ the term multiplying $f_{vv}$ vanishes on the section, the mixed Hessian is $O(r_0^2)$ and derivatives of the metric multiply $O(r_0^3)$ gradients.

Consider a nonstationary tail converging to $(0,0,z_*)$ without exponential convergence. It eventually satisfies
\begin{equation}\label{eq:I6}
 |v|\le K_0 r_0^3 .
\end{equation}
Indeed $(|v|)'\le-\kappa|v|+Cr_0^3$ for $v\ne0$, by integration of $\mathsf P_v$, and $|\dot \zeta|\le C(r_0^3+|v|)$. Choose $K_0>2C/\kappa$. On the nonzero boundary $|v|=K_0r_0^3$, the first bound is at most $-\kappa K_0r_0^3/2$ while $|(K_0r_0^3)'|\le C_{K_0}r_0^5$. After shrinking, the field points strictly inwards. The boundary with $v=x=0$ is stationary. Remaining outside forever would give $(|v|)'\le-\kappa|v|/2$ and $|(\mathsf P,\mathsf Y)|\le C|v|$ by~\eqref{eq:I5} and smoothness, which implies exponential convergence. This proves~\eqref{eq:I6}.

In~\eqref{eq:I6}, $r_0>0$ by uniqueness. Taylor expansion using $f_v(0,\zeta)=O(r_0^3)$ yields
\[
 f=F_z(x)+O(r_0^6)\le Cr_0^4 .
\]
Conversely Lemma~\ref{lem:quartic} and local smooth inversion give $r_0\le C f^{1/4}$ since the limiting $x$ is zero. Hence $F_z(x)\ge c r_0^4$ eventually. We have $r_0\le Ct^{-1/2}$ by Lemma~\ref{lem:quartic}, and $|\dot r_0|\le Cr_0^3$ implies $(r_0^{-2})'\le C$, giving the reverse bound. In summary,
\begin{equation}\label{eq:I7}
 r_0\asymp t^{-1/2},\qquad |v|=O(t^{-3/2}),\qquad |z-z_*|=O(t^{-1/2}),
\end{equation}
where the last estimate follows from the length bound.

Set $\tau=\log t$, $\omega=\sqrt t\,x$, $F_*=F_{z_*}$ and $D=G_{xx}(0,0,z_*)$. Then
\[
 \frac{d\omega}{d\tau}=-D\nabla\mathsf U(\omega)+O(e^{-\tau/2}),\qquad
 \mathsf U(\omega)=F_*(\omega)-\tfrac14 \omega^TD^{-1}\omega .
\]
In fact the error in using $\mathsf Y(0,\zeta)$ is $O((r_0^2+|v|)|v|)$ by~\eqref{eq:I5}. In its $x$ component the $z$ gradient contributes $O(t^{-2})$, and freezing the smooth coefficients at the limit costs $O(t^{-1/2}r_0^3)$. Multiplication by $t^{3/2}$ and cubic homogeneity of $\nabla F_*$ give the equation.

The bounded vector $\omega$ converges. To see this set $l=e^{-\tau/2}$ and $\mathcal U(\omega,l)=\mathsf U(\omega)+C_0 l^2$. Since $dl/d\tau=-l/2$, positive definiteness of $D$ and Young's inequality give, for $C_0$ large,
\[
 \frac{d\mathcal U}{d\tau}\le-c(|\nabla \mathsf U|^2+l^2),\qquad
 \left|\frac{d(\omega,l)}{d\tau}\right|\le C(|\nabla \mathsf U|+l).
\]
The polynomial $\mathcal U$ decreases to a finite limit $u_*$ on this bounded curve. Apply Lemma~\ref{lem:level} on a ball containing it. Since $|\nabla\mathcal U|\asymp|\nabla \mathsf U|+l$, the negative derivative of $(\mathcal U-u_*)^{1-\theta}$ bounds the speed from below up to a positive constant. This gives finite length and $\omega\to\omega_*$. Since $d\omega/d\tau$ has the limit $-D\nabla \mathsf U(\omega_*)$, which must be zero, and $D$ is invertible, $\nabla \mathsf U(\omega_*)=0$. By~\eqref{eq:I7} and $F_z(x)\ge c r_0^4$, $F_*(\omega_*)>0$.

\subsection{Differences of tails}\label{sec:diff}

Write $\omega_*=(A_*,B_*)$ and $J\omega_*=(A_*,-B_*)$. The quartic $F_*$ is constant along $(e^\sigma A_*,e^{-\sigma}B_*)$ since the product is fixed. The acceleration at zero is $\omega_*$, so
\[
 D^2F_*(\omega_*)[J\omega_*,J\omega_*]=-DF_*(\omega_*)[\omega_*]=-4F_*(\omega_*)<0 .
\]
Thus the matrix
\[
 M_*=-G_{\zeta\zeta}(0,0,z_*)\begin{pmatrix}D^2F_*(\omega_*)&0\\0&0\end{pmatrix}
\]
has a positive eigenvalue and is diagonalizable over the reals. Indeed conjugation by the positive square root of the metric block gives a symmetric matrix congruent to the negative block Hessian.

Fix a limit pair $(z_*,\omega_*)$ and use a fixed linear change on differences in $\zeta$ diagonalizing $M_*$. Write $p$ for the component in the top eigenspace with eigenvalue $\lambda>0$, and $q$ for the remaining component. Choose $0<\delta<\lambda/4$ such that all remaining eigenvalues are at most $\lambda-4\delta$ if present.

For a fixed positive integer $\varkappa$ restrict attention to tails satisfying for $t\ge T$
\[
 |v|\le \varkappa t^{-3/2},\qquad z\in \mathcal V,\qquad \sqrt t\,x\in \mathcal U_0 ,
\]
where $\mathcal V,\mathcal U_0$ are small open balls about $z_*,\omega_*$. These restrictions hold also on the segment joining any two positions at each time. Uniformly on these segments $t\mathsf Y_{\zeta}$ is within $\delta/4$ of $M_*$ in the diagonalizing coordinates after shrinking the balls and increasing $T$. Indeed
\[
 \mathsf Y_{\zeta}(v,\zeta)=-G_{\zeta\zeta}(0,\zeta)D^2\mathcal F(\zeta)+O(r_0^3+|v|)
\]
by differentiation on the section and smoothness. The $xx$ block of $tD^2\mathcal F$ equals $D^2F_z(\sqrt t\,x)$ and the mixed and $zz$ blocks are $O(t^{-1/2})$ and $O(t^{-1})$. This proves the uniform approximation by continuity. Also~\eqref{eq:I5} and smoothness give
\[
 t\|\mathsf Y_v\|+t\|\mathsf P_{\zeta}\|\le C_1,\qquad \operatorname{sym}\mathsf P_v\le-\kappa I
\]
in the fixed coordinates.

For two distinct solutions let $d_v$ be their fast difference and consider the cone
\[
 |q|\le |p|,\qquad |d_v|\le\eta |p|
\]
with $C_1\eta<\delta/4$, $\eta>0$. The difference never vanishes by uniqueness, hence $p\ne0$ in the cone. Integrate the derivative of the field along the joining segment. In the slow equations multiplied by $t$, the error from the diagonal model has norm at most $(\delta/4)(|p|+|q|)+C_1|d_v|<\delta|p|$. Thus
\[
 t(|p|)'\ge(\lambda-\delta)|p|,\qquad
 t(|q|)'\le(\lambda-3\delta)|p|\quad\text{when }|q|=|p|,
\]
with the first inequality throughout the cone. On $|d_v|=\eta|p|$,
\[
 (|d_v|)'\le(-\kappa\eta+2C_1/t)|p|<0
\]
for $T$ large. These strict boundary inequalities make the cone forward invariant. Entry would force $|p|$ to grow at least as a positive multiple of $t^{\lambda-\delta}$, contradicting boundedness. Therefore at time $T$ each distinct pair satisfies $|p|\le\max(|q|,|d_v|/\eta)$. The positions form a Lipschitz graph over a subset of the other components. Its dimension is strictly below the ambient dimension because the top eigenspace is nonzero, so it is null.

For each $\varkappa$ in each chart choose a countable subcover of the possible limit pairs by the open products $\mathcal V\times\mathcal U_0$, keeping the corresponding fixed diagonalizations and lower bounds on $T$. Every tail in~\eqref{eq:I7} with convergent $\omega$ lies in one such family for some $\varkappa$ and sufficiently large integer $T$. There are finitely many prefix and suffix rank patterns. For each, the small charts centred at the corresponding minima have a countable subcover of that subset, and Lemma~\ref{lem:rescoords} ensures that the limiting $x$ in every such chart is zero. Time pullback and countable union prove nullity. Together with the global convergence argument at the start of this appendix and Lemmas~\ref{lem:morsebott} and~\ref{lem:notMB}, this proves Theorem~\ref{thm:main} for $N=2$. \hfill$\square$

%% file: appJ.tex
\section{Proof of Corollary~\ref{cor:three} and Proposition~\ref{prop:poly}}\label{app:J}

\subsection{A depth-three consequence}\label{sec:depththree}

\begin{proof}[Proof of Corollary~\ref{cor:three}]
If $d=0$ the loss is constant and the claim is trivial. Assume $d>0$. Split at a hidden vertex of width one. The reduced product is a column times a row and $M=0$. Hence $f=2g(a)h(b)$ on disjoint physical variables, where $g$ and $h$ are half the squared norms of the products on the two sides. Label the one-layer side $g$ and the two-layer side $h$. The input side includes the fixed right factor $S^{1/2}$, so each side is itself a zero-target problem with invertible input matrix, using identity input on the output side.

Write $a(s),b(u)$ for the separate gradient flows from the chosen starts. Outside a null set their limits are Morse-Bott zeros by the depth-one formula of Section~\ref{sec:saturated}, Theorem~\ref{thm:main} for $N=2$ and Fubini's theorem. Both initial losses are positive outside zero sets of nonzero polynomials, and remain positive for finite times by uniqueness. The coupled flow is $(a(s(t)),b(u(t)))$ with
\[
 \dot s=2h(b(u)),\qquad \dot u=2g(a(s)),\qquad s(0)=u(0)=0
\]
by the chain rule. These times exist globally since their derivatives are bounded by the initial losses times two. At least one time tends to infinity, since otherwise both derivatives have positive limits. If both times tend to infinity, differentiation and integration give
\[
 \int_0^\infty g(a(s))\,ds=\int_0^\infty h(b(u))\,du
\]
as the two integrals up to the moving times have identical derivatives. This equality is exceptional. The left integral equals $|a(0)|^2/4$, since along the separate depth-one flow $d|a|^2/ds=-2\langle a,\nabla g(a)\rangle=-4g(a)$ and $a(s)\to0$. The right integral depends only on $b(0)$ and is measurable as an increasing limit of continuous finite-time integrals. Each fixed value, including infinity, gives a null level set on the left. Fubini's theorem proves the assertion.

Thus almost surely exactly one side reaches a Morse-Bott zero in the limit and the other has positive limiting loss. Near this limit, say $g=0$ and $h>0$, the critical equation in $a$ forces $\nabla g=0$, hence $g=0$ locally. The critical set is the product of that minimum manifold with the other variables, and its Hessian is $2h D^2g$ on the first variables and zero elsewhere. The reversed case is identical. Lemma~\ref{lem:morsebott} finishes the proof.
\end{proof}

\subsection{Polynomial decay}\label{sec:polydecay}

\begin{proof}[Proof of Proposition~\ref{prop:poly}]
Take scalar layers, $X=1$, $Y=0$ and all initial weights equal to $a>0$. Symmetry and uniqueness keep all weights equal to $x(t)$, with $\dot x=-x^{2N-1}$. Hence
\[
 x(t)=\big(a^{-(2N-2)}+(2N-2)t\big)^{-1/(2N-2)},\qquad
 f(t)=\tfrac12 x(t)^{2N},\qquad |W(t)-W_\infty|=\sqrt N\,x(t).
\]
This gives the stated formula. At the origin the Hessian is zero and the pair $i=1$, $j=N$ satisfies~\eqref{eq:pair}.
\end{proof}